\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,tikz}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}

\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Turnaround in a Newtonian model of supernova ejecta}
\author{Teo and ChatGPT}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We derive the Press-Schechter mass law for white noise in the large $N$ limit of a Newtonian model of supernova ejecta. A Gaussian potential field perturbs the uniform expansion of a bound layer around a moving remnant. Around each particle we seek the largest ball of matter whose volume has begun to decrease. We call its mass the turnaround mass. Near maximum expansion, with high probability, such balls are already shrinking while every particle in the bulk is still moving outward. For a particle sampled in proportion to its mass, the reciprocal of the turnaround mass converges in law to a Brownian first passage time. Counting close pairs gives the same law. Requiring contraction in all $3$ mean principal directions changes both tails. At large masses the Press-Schechter factor $2$ becomes $2.71672$. As $m\to0$, the fraction of matter assigned a mass below $m$ is asymptotic to a constant times $m^{\alpha/2}$, with $\alpha\simeq0.29137132$. Both values are rigorous to the precision shown.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Let us start by blowing up a star. For reasons of economy we shall use one which has already exploded, namely the star responsible for Cassiopeia A.

One can do a rather nice piece of mechanics with photographs of this object. Pick a few bright knots of debris, measure their velocities in the plane of the sky and run the film backward. If they started together and kept their velocities, the trajectories should meet. In coordinates relative to the explosion center this gives
\[
 x_\perp=\tau v_\perp ,
\]
where $\tau$ is the time elapsed since the explosion. One can thus date an explosion which one has missed.

How well does this work? Thorstensen, Fesen and van den Bergh \cite{TFB} measured the motions of $21$ main shell knots and $17$ outer knots. Extrapolating the outer knots at constant velocity gave a convergence date of $1671.3\pm0.9$. The same authors observed that allowing for a small deceleration could move the date to $1680$. A good deal of mechanics can hide in those $9$ years.

Now run the film forward. A knot is traveling away from the explosion center. Can it be shrinking at the same time? Of course it can. Here is a more interesting question. Can gravity make a positive fraction of the debris start contracting locally while \emph{every single particle} in the region under study is still moving outward? And if so, how much matter is involved in each of these contractions?

The answers will involve Newton, a little geometry and the square of a Gaussian variable.

\medskip

We should explain which part of the explosion we are going to study. The matter thrown out by a supernova is called the ejecta. Some of it can remain gravitationally bound and return toward a compact stellar remnant. The accretion of returning matter is called fallback. The spectacular fast knots visible in Cassiopeia A give us a way to understand the initial velocity field. Even a knot at a projected distance of $1$ pc moving at $3500$ km/s in the plane of the sky would need a central mass exceeding a billion solar masses to bind it by itself.

Our subject is slower, bound material. We start the clock after the impulse, prescribe a nearly homogeneous expanding layer and let its particles and a central mass attract one another by Newton's law. We keep the self-gravity of the layer and allow the central mass to move. Gas pressure, radiation, shocks and accretion are outside the equations. The calculation ends well before the particles could reach the central object.

In the simplest experiment the initial velocity is $v=Hx$, a homologous expansion. For $2$ particles the initial relative velocity is $H$ times their separation vector, so the same law holds as seen from either particle. We choose time units with $H=1$. The initial density is chosen so that the unperturbed layer doubles its radius before turning. The same radial equation occurs in the spherical infall model of Gunn and Gott \cite{GG}. Here the common turning time is a choice of initial conditions. We shall also vary the central mass and see how the synchronization is lost.

Consider now the following measurement. Pick a particle, draw a ball about its initial label, and follow the same matter in time, however its shape may change. Record the first instant when its volume stops increasing and starts decreasing. We call this \emph{volume turnaround}. At a given observation time, scan the label balls from large to small and take the largest mass for which this reversal has already occurred. We call it the turnaround mass at the chosen particle.

For comparison, the \emph{radial turnaround} of one particle is the instant when its distance from the central remnant passes through a maximum. The first measurement concerns the motion inside a piece of ejecta. The second refers to the remnant. We will obtain different time scales for these $2$ measurements.

\medskip

In a simulation of a stellar explosion, Chan et al. \cite{Chan18} followed the matter up to shock breakout. Moriya et al. \cite{Moriya} then used ballistic shell trajectories to estimate how much of it would fall back and when. Chan, M\"uller and Heger \cite{Chan20} studied the effect of asymmetries on the motion of the remnant in three-dimensional simulations. Here we ask what happens inside the returning matter before any of it has come back.

There is a separate history to the mass calculation. Press and Schechter \cite{PS} proposed a self-similar law for the masses of gravitational condensations. Bond, Cole, Efstathiou and Kaiser \cite{BCEK} obtained its factor of $2$ from Brownian first passage. Tanoglidis, Pavlidou and Tomaras \cite{TPT} use a turnaround threshold in the Press-Schechter calculation. Our problem is to identify an event in the motion of Newtonian particles for which one can prove such a law. The Gaussian statistics enter through the initial data. The event, the time scale and the error estimates come from the mechanics.

We first do the calculation for a full ball. Take $G=1$ and density $\rho=3/(4\pi)$, so a ball of radius $R$ has mass $R^3$. For the uniform expansion with initial velocity $v=x$ the scale factor satisfies
\[
 a''=-1/a^2,\qquad a(0)=a'(0)=1.
\]
It reaches $2$ at $T=1+\pi/2$. We want to see which pieces of the ball turn a little earlier.

Take $h=1/n$, $L=\log n$, $l=1/L$ and $\varepsilon=h^{3/4}$. To taper the density at radius $s$, write $f_s(q)=f((|q|-s)/L)$ with $f$ smooth and nonincreasing, equal to $1$ up to $0$, positive on $(0,1)$ and zero from $1$ on. Give the labels $q_i\in h\mathbb Z^3$ masses $m_i=h^3\rho f_{L^2}(q_i)$, keeping only positive masses.

For the randomness use standard Gaussian white noise $W$ on $\mathbb R^3$. Smooth $-1/(4\pi|x|)$ by convolution with $l^{-3}\eta(x/l)$, for a smooth compactly supported radial probability density $\eta$, and call the result $\Gamma_l$. Put
\[
 \psi(q)=\rho^{-1/2}f_{L^2-2L}(q)
 W\big(\Gamma_l(q-\cdot)-\Gamma_l(-\cdot)\big).
\]
Throw the particles outward with
\[
 x_i(0)=x_i'(0)=q_i-\varepsilon\nabla\psi(q_i)
\]
and let them attract one another by Newton's inverse square law. The smoothing concerns only the initial data.

Around each bulk label $|q_i|\le L^2-3L$ test all balls of radii $l\le R\le L$. Interpolate the motion affinely on the $6$ tetrahedra obtained by ordering the local coordinates in each lattice cube. At time
\[
 t_h(c)=T-(3+\pi)c\varepsilon,\qquad c>0,
\]
take the supremum of $R^3$ over balls whose volume derivative is at most zero. This is the turnaround mass. Use zero outside the bulk, for an empty scan or if the motion or interpolation fails on the observation interval. Thus $c$ measures how early we look. Both the density fluctuations on any fixed mass scale and the time advance that we want to detect tend to zero.

\begin{introthm}
For some fixed $T_1>T$, with probability tending to $1$ as $n\to\infty$ the particles have no collisions on $[0,T_1]$. For fixed $m,c>0$ the fraction of total mass in particles with turnaround mass at least $m$ at time $t_h(c)$ converges in probability to
\[
 F_c(m)=2\overline\Phi(c\sqrt m)
       =\int_m^\infty \frac{c}{\sqrt{2\pi y}}e^{-c^2y/2}\,dy ,
\]
where $\overline\Phi$ is the upper tail of the standard normal law.
\end{introthm}

In particular, sample a particle with probability proportional to its mass. Its turnaround mass converges in law to $Z^2/c^2$, with $Z$ standard normal. At several observation times the inverse masses are the first passage times of a single Brownian path in the limit.

A ball can lose volume while getting longer in one direction. What happens when we require contraction in every direction? Lee and Shandarin \cite{LS} use the smallest eigenvalue of a deformation tensor. Shen et al. \cite{Shen} distinguish structures by the number of axes along which collapse has taken place. We ask when contraction has begun.

\begin{introthm}
In the full ball experiment at $t_h(c)$, require the volume average of the symmetric velocity gradient over the deformed ball to be negative semidefinite. For fixed $c,m>0$ the mass fraction passing this test at some mass at least $m$ converges in probability to $F_c^{(3)}(m)$, with
\[
 F_c^{(3)}(m)\sim C(c\sqrt m)^{-6}e^{-c^2m/2}
 \qquad(m\to\infty)
\]
for a universal constant $0<C<\infty$. The particle limit is taken first.
\end{introthm}

For volume, scanning over all masses above $m$ doubles the probability obtained by testing $m$ alone. For contraction in all $3$ directions the factor is strictly larger than $2$. For large masses our first simulations gave a number suspiciously close to $e=2.71828\ldots$. Rational arithmetic puts the limit between $2.7167224$ and $2.7167248$. This gives $C\simeq40.7882$. At the small mass end the factor tends to $12.55084\ldots$ The fraction of particles missing the directional test is then asymptotic to a constant times $(c\sqrt m)^\alpha$, where we prove $0.291371320<\alpha<0.291371322$.

Now try to make a catalog of objects. If $2$ particles belong to the same object, they must agree on its mass. How often can we arrange this?

\begin{introthm}
Fix $c>0$, $0<m<M<\infty$ and $0<D<\infty$. In the full ball experiment at $t_h(c)$ consider disjoint groups of particles of label diameter at most $D$ and masses in $[m,M]$. For fixed $0<\delta<m/12$, the largest mass fraction of particles whose turnaround mass agrees with their group's mass to within $\delta$ is at most $C\delta^{1/4}+o_P(1)$, with $C$ independent of $\delta$. In particular this fraction tends to zero in probability for every $\delta_h\downarrow0$.
\end{introthm}

A small fixed tolerance can allow a positive fraction of matches. The question here is agreement particle by particle. Two assignments can have identical histograms without agreeing at a single particle.

We finally put back the compact remnant. For $0<\beta<1$ cut out a cavity of radius $R_*=\beta L^2$. Multiply the original density by $1-f_{R_*}$ and the potential $\psi$ by $1-f_{R_*+2L}$. Use the resulting masses and initial data as before, restricting the bulk further to $|q_i|\ge R_*+4L$. Put all the removed continuum mass into one Newtonian particle at the center, initially at rest. It carries a limiting fraction $\beta^3$ of the total mass and moves under the attraction of the ejecta.

\begin{introthm}
In this ejecta experiment Theorems A-C hold with groups and mass fractions taken over the ejecta alone. For fixed $c>0$, with probability tending to $1$, every bulk particle is still moving away from the remnant at $t_h(c)$. Yet the limiting ejecta mass fraction with volume turnaround mass at least $m$ is $2\overline\Phi(c\sqrt m)>0$ for every fixed $m>0$. At an ejecta particle sampled by mass the radial turnaround time fluctuates about $T$ on the smaller scale $\varepsilon L^{-3/2}$.
\end{introthm}

In the limit, knowing that the material around a tagged particle has passed the volume test above a fixed mass does not change the distribution of its radial turnaround time. An error of relative order $\sqrt{\varepsilon}$ in the remnant mass changes radial motion to first order. Its effect on volume starts at second order and gives a threshold depending on the initial radius.

Can we dispense with the tetrahedra? Mark the particles of a given ball in red and count close pairs of red particles. As the ball expands we expect the count to decrease. When does it start increasing again?

\begin{introthm}
In the ejecta experiment, for each tested ball count distinct pairs of its particles with weight
\[
 \left(1-\frac{|x_i(t)-x_j(t)|^2}{h}\right)_+^4,\qquad s_+=\max(s,0).
\]
With probability tending to $1$ each count has a unique minimum on $[0,T_1]$. Its time differs from the time of maximum volume by $o(\varepsilon)$ uniformly over the balls. Scanning for balls whose counts have turned by $t_h(c)$ gives the same limiting mass law $2\overline\Phi(c\sqrt m)$ for $c,m>0$. At each such threshold the fraction of ejecta mass on which the $2$ tests disagree tends to zero in probability.
\end{introthm}

The distance $\sqrt h$ tells us when a pair is close. The radius of the ball we marked in red tells us how much matter we are testing. We vary only the latter. In a version with the distance cutoff between $2h$ and $2\sqrt2h$, the $6$ nearest lattice neighbors of each interior particle suffice near maximum expansion. In fact we can recover the same limiting mass law from $2$ snapshots. We need the three-dimensional positions of the marked particles at $t_h(c)$ and $t_h(c)+h$.

\medskip

We view this as a first step toward a complete and rigorous derivation of the statistical theory of gravitational concentration from Newtonian mechanics.

How much concentration can the initial velocities produce by themselves? How much does gravity add? What makes the particles stay together?

For the first question there is a delightful experiment in Chapter 9 of Arnold \cite{Arnold}. Switch gravity off. Let each particle keep the velocity $u(q)$ assigned to its starting point $q$. The map $q\to q+tu(q)$ can fold when faster particles overtake slower ones. Several streams then pass through the same place. At a fold the Jacobian vanishes. For comparison, in our unperturbed explosion the Jacobian is $J(t)=a(t)^3$, so at maximum expansion we have
\[
 J'(T)=0,\qquad J(T)=8 .
\]
Thus we can detect the beginning of contraction while the map is still perfectly regular.

To see where the $3$ directions enter, consider the approximate motion $\alpha(t)q+\gamma(t)p(q)$ of Zel'dovich \cite{Zel}. If $Dp$ is symmetric with eigenvalues $-\lambda_i$, the Jacobian is
\[
 (\alpha-\gamma\lambda_1)(\alpha-\gamma\lambda_2)(\alpha-\gamma\lambda_3).
\]
Doroshkevich \cite{Doro} computed the joint distribution of the $3$ eigenvalues for a Gaussian deformation field. Arnold, Shandarin and Zel'dovich \cite{ASZ} studied the singularities in $1$ and $2$ dimensions. Here we can see the effect of shape even before such a singularity occurs, by comparing Theorems A and B.

One can also give each particle a random velocity independent of its position and of all the other velocities. Two particles starting side by side can then immediately go their separate ways. We can still count close pairs, and even run the same initial data twice, once with gravity and once without it. Do the extra pairs brought together by gravity stay together? And if so, how many of them belong to the same group?

The paper is organized as follows. Sections 1-2 introduce the experiment and Sections 3-5 establish the mechanical estimates. Sections 6-7 derive the mass law by volume and by pairs. Sections 8-9 deal with shape and groups. Sections 10-11 put back the remnant and compare the turnaround times. Section 12 returns to photographs and examines how far we can vary the measuring distance and the size of the perturbation.

\medskip

{\em Acknowledgments.} We would like to thank Bertrand Deroin, Rapha\"el Krikorian, Claude Opus and Jean-Marc Schlenker for several useful discussions on these topics over the years.

\section{How far will the ejecta go?}

A supernova can leave a compact object at the center and send material outward at a wide range of speeds. We would like to know which parts of the ejecta have enough energy to escape. Let us begin with the simplest calculation, retaining the units for the moment.

A uniform spherical shell attracts a particle outside it as if all the mass were at the center, and the force on a particle inside it is zero. Indeed, the average of $1/|x-y|$ over $|y|=s$, with $r=|x|$, is
\[
 \frac12\int_{-1}^1\frac{du}{\sqrt{r^2+s^2-2rsu}}
 =\frac{r+s-|r-s|}{2rs}=\frac1{\max(r,s)}.
\]
Differentiating off the shell gives the assertion.

Consider a pressureless spherical flow. If the shells keep their order, a shell starting at radius $q>0$ sees a constant interior mass $\mathcal M(q)$, including any compact remnant. The radius $r(t)$ satisfies
\[
 r''=-\frac{G\mathcal M(q)}{r^2},\qquad r(0)=q,\qquad r'(0)=v>0.
\]
A dimensionless number answers our question.

\begin{prop}
Suppose $\mathcal M(q)>0$ and let $\chi=qv^2/(2G\mathcal M(q))$. Under the shell equation a finite radial turnaround occurs exactly when $\chi<1$. In this case
\[
 r_{\max}=\frac{q}{1-\chi}
\]
provided the shell description remains valid up to that time.
\end{prop}
\begin{proof}
Multiply the equation by $r'$ and integrate. We obtain
\[
 \frac{(r')^2}{2}-\frac{G\mathcal M(q)}{r}
       =\frac{G\mathcal M(q)}{q}(\chi-1).
\]
For $\chi\ge1$ the velocity stays positive at all finite radii. Otherwise its square has a simple zero at the displayed radius, reached in finite time by integrating $dr/r'$. The acceleration is strictly negative there.
\end{proof}

Let us try the calculation on Cassiopeia A. Fesen et al. \cite{Fesen} report speeds in the plane of the sky of order $3500$-$6000$ km/s for optical ejecta in its main shell. Jung et al. \cite[Table 5]{Jung} find a main shell radius of about $1.65$ pc at an adopted distance of $3.4$ kpc. Take, for illustration, $q_\perp=1$ pc and $v_\perp=3500$ km/s. For binding by a central point mass $M$ alone, even the projected data require
\[
 M>\frac{q_\perp v_\perp^2}{2G}
   \simeq 1.4\times10^9 M_\odot .
\]
Indeed the true distance and speed dominate their projections, and $1$ pc is about $3.09\times10^{16}$ m while $GM_\odot$ is about $1.33\times10^{20}\ \mathrm{m}^3/\mathrm{s}^2$. These scales illustrate the test for a hypothetical knot.

We are evidently out of luck if we want a stellar mass to bring this fast material back. Fesen et al. \cite{Fesen} do see gas stripped from knots and slowed by the reverse shock. A moving shock front, a decelerating knot and a particle reversing its radial velocity are $3$ different things.

Now consider slower material. In the $40M_\odot$ explosion simulation used by Moriya et al. \cite[Section 2]{Moriya}, the mass budget at shock breakout was about $19M_\odot$ in the black hole, $10M_\odot$ in bound ejecta and $11M_\odot$ in unbound ejecta. The authors then used the above shell equation to estimate fallback. We study the bound component alone. Escaping material would exert zero inward force if it occupied exterior spherical shells retaining their order.

For a homologous initial field $v=Hq$ the parameter is
\[
 \chi(q)=\frac{H^2q^3}{2G\mathcal M(q)}.
\]
A uniform ball of density $\rho_0$ has $\mathcal M(q)=4\pi\rho_0q^3/3$. The choice $H^2=4\pi G\rho_0/3$ gives $\chi=1/2$ on every shell. This fixes a dimensionless energy ratio. Simply choosing units to set $H=1$ would leave that ratio open. Replacing the inner ball by a point of the same mass leaves $\chi$ unchanged on the outer shells. This observation will let us treat a central remnant in Section 10.

From now on take $G=H=1$. Put $\rho=3/(4\pi)$. With this choice the mass inside a ball of radius $R$ at density $\rho$ is $R^3$. If the sphere initially at $R$ moves to $a(t)R$, and the spheres keep their order, its acceleration is $-R/a^2$. The radius has disappeared from the equation for $a$. This is why a whole range of scales can turn at once.

\begin{prop}
For $0\le k\le1$ let $A(t,k)$ solve $A''=-k/A^2$ with $A(0,k)=A'(0,k)=1$, where primes denote time derivatives. The solution $a(t)=A(t,1)$ reaches $2$ at $T=1+\pi/2$ and $a''(T)=-1/4$. On some fixed interval $0\le t\le T_1$ with $T_1>T$, we have $A(t,k)\ge a(t)>0$ and $\partial_k A(t,k)\le0$.
\end{prop}
\begin{proof}
Conservation of energy gives $(a')^2=2/a-1$. Putting $a=1-\cos u$ in the time integral from $1$ to $2$ gives $\int_{\pi/2}^\pi(1-\cos u)\,du=1+\pi/2$. Choose $T_1$ just past $T$. The solution with a smaller $k$ has weaker inward acceleration as long as it lies above the other one, hence stays above it by comparison. Smooth dependence on $k$ now gives the derivative assertion.
\end{proof}

To see why shape matters, take a group with positions $y_i$ relative to its center of mass. Put
\[
 Q=\sum_i m_i y_i y_i^t,\qquad I=Tr(Q).
\]
With $Tr$ the ordinary trace, write $K$ for the internal kinetic energy and $U=-\sum_{i<j}m_im_j/|y_i-y_j|$ for the internal potential energy.

\begin{prop}
For a fixed instantaneous configuration subject to one additional mass $m_0$ at $Ru$ relative to the center, $|u|=1$, we have
\[
 \frac12 I''=2K+U+\frac{m_0}{R^3}(3u^tQu-I)+O(R^{-4})
\]
as $R\to\infty$, uniformly in $u$.
\end{prop}
\begin{proof}
Differentiate the sum of squares twice. The common acceleration of the center drops out since $\sum m_i y_i=0$. Each internal pair contributes its potential energy. Expand the external acceleration at $y=0$. The constant term drops out for the same reason, and the derivative is $m_0(3uu^t-1)/R^3$, with $1$ denoting here the identity matrix.
\end{proof}

For example, take $I'=0$, $2K+U=0$ and $Q=diag(d,d,e)$, with $d\ne e$. The sign to test is that of $(e-d)(3u_3^2-1)$. Since $u_3$ is uniform on $[-1,1]$ for a uniform direction in space, we obtain
\[
 \lim_{R\to\infty}P(I''<0)=
 \begin{cases}
  1/\sqrt3 & (e>d),\\
  1-1/\sqrt3 & (e<d).
 \end{cases}
\]
This test concerns an instantaneous change of the moment of inertia. We now follow volumes in time.

\section{The particle experiment}

We use a large core so that we can repeat the same measurement at many different locations in one cloud. A smooth edge helps with the quadrature of the singular force. All the particles, including those near the edge, evolve by exactly the same equation.

\begin{defn}
Let $h=1/n$, $L=\log n$, $l=1/L$ and $\varepsilon=h^{3/4}$, for $n$ sufficiently large. Choose a smooth nonincreasing cutoff $0\le f\le1$, equal to $1$ on $(-\infty,0]$, positive on $(0,1)$ and zero on $[1,\infty)$. Put
\[
 \rho_L(q)=\rho f\left(\frac{|q|-L^2}{L}\right),\qquad
 m_i=h^3\rho_L(q_i).
\]
The labels $q_i$ are the points of $h\mathbb Z^3$ of positive mass. We call those with $|q_i|\le L^2-3L$ the bulk labels.
\end{defn}

Thus $N\sim (4\pi/3)L^6h^{-3}$, the total mass is asymptotic to $L^6$, and the bulk carries a fraction tending to $1$. A fixed positive mass involves order $h^{-3}$ particles and a vanishing fraction of the cloud.

We explain the noise normalization. For real $g\in L^2(\mathbb R^3,dx)$ write $W(g)$ for centered Gaussian white noise, with $E(W(g)W(k))=\int gk\,dx$. One construction is to expand $g$ in an orthonormal basis and replace the basis vectors by independent standard normals. Use a smooth radial mollifier $\eta\ge0$ of compact support and integral $1$, and put
\[
 \eta_l(x)=l^{-3}\eta(x/l),\qquad
 \Gamma(x)=-\frac1{4\pi |x|},\qquad
 \Gamma_l=\Gamma*\eta_l .
\]
Thus $\Delta\Gamma_l=\eta_l$. The potential is pinned at the origin to make the integral at infinity convergent.

\begin{defn}
With $f$ as above set
\[
 \begin{split}
 \psi_l(x)&=\rho^{-1/2}W\big(\Gamma_l(x-\cdot)-\Gamma_l(-\cdot)\big),\\
 \psi(x)&=f\left(\frac{|x|-(L^2-2L)}{L}\right)\psi_l(x).
 \end{split}
\]
For a parameter $0\le\theta\le1$ take the initial positions and velocities
\[
 x_i(0)=q_i-\theta\varepsilon\nabla\psi(q_i),\qquad
 x_i'(0)=q_i-\varepsilon\nabla\psi(q_i).
\]
We use $\theta=1$ unless otherwise specified. With $\theta=0$ only the velocities are random.
\end{defn}

In particular, at $\theta=1$ the initial expansion is exactly $x_i'(0)=x_i(0)$. For either choice the particle equations are
\[
 x_i''(t)=\sum_{j\ne i}m_j\,\frac{x_j(t)-x_i(t)}{|x_j(t)-x_i(t)|^3}.
\]
We use no force cutoff. The smoothing length $l$ concerns only the initial data. This ensemble contains correlations between particles, since they sample a common random field. Independent uniform point positions would give a different problem at small distances.

For general $\theta$ define $b$ by $b''=2b/a^3$, $b(0)=\theta$, $b'(0)=1$. There is a shortcut for solving this equation. Translating time in the equation for $a$, or replacing $a(t)$ by $\lambda a(t/\lambda^{3/2})$, gives another solution of the same equation. Differentiating in the $2$ parameters gives the solutions $a'$ and $a-3ta'/2$ of the equation for $b$. Matching the initial conditions gives
\[
 b=2(1+\theta)a-\big(3(1+\theta)t+2+\theta\big)a'.
\]
Thus $b(T)=4(1+\theta)$ and $b'(T)=(3(1+\theta)T+2+\theta)/4>0$. We observe the particles at
\[
 t_h(c)=T-\varepsilon\frac{c b'(T)}{3|a''(T)|},\qquad c>0.
\]

For $\theta=1$ this gives $b(T)=8$, $b'(T)=3(3+\pi)/4$ and $t_h(c)=T-(3+\pi)c\varepsilon$. For $\theta=0$ we have $b(T)=4$ and $b'(T)=(10+3\pi)/8$. We keep $\varepsilon=h^{3/4}$ for the main calculation. In Section 12 we show that the matched experiment works for every $\varepsilon=h^\gamma$ with $0<\gamma<2$.

We measure volume using only the particle positions and velocities. Subdivide every full lattice cube in the core into the $6$ tetrahedra obtained by ordering its $3$ local coordinates. Use the resulting continuous piecewise affine interpolation $X_h(t,q)$ of the positions, and its time derivative for velocities. No forces are applied along the edges of the tetrahedra.

\begin{defn}
For a bulk label $q$ and $1/L\le R\le L$, let $B=B(q,R)$ be the label ball and let $\Omega=X_h(t,B)$. With $v_h(t,X_h(t,p))=\partial_t X_h(t,p)$ put
\[
 S_h(t,q,R)=\frac{1}{|\Omega|}\int_\Omega
                 \frac{D v_h+(D v_h)^t}{2}\,dx .
\]
We use these quantities while the interpolation is one-to-one and orientation preserving on the region in question.
\end{defn}

Indeed $Tr(S_h)=\partial_t\log|\Omega|$ by differentiating the determinant in each tetrahedron. A unit vector $e$ gives the average instantaneous fractional rate of stretching in direction $e$ through $e^tS_he$. The condition $S_h\le0$ refers throughout to this averaged tensor. Local stretching somewhere in the ball is allowed.

\begin{defn}
At time $t_h(c)$ assign to each bulk label the $2$ masses
\[
 \begin{split}
 M_h(q,c)&=\sup\{R^3:1/L\le R\le L,\ Tr(S_h(t_h(c),q,R))\le0\},\\
 M_h^{(3)}(q,c)&=\sup\{R^3:1/L\le R\le L,\ S_h(t_h(c),q,R)\le0\}.
 \end{split}
\]
Use zero for an empty set, for labels outside the bulk, or if the classical solution or the required interpolation fails to exist through $T_1$.
\end{defn}

The mass $R^3$ is exact for the label volume at density $\rho$. The sum of the particle masses in the ball differs from it by $O(hR^2)$, from the cubes meeting the boundary. All limiting distributions below are unchanged if these exact particle sums are used instead.

\section{The response to a displacement}

Our first task is to justify a perturbation calculation in a system with a singular force. We first find an approximate motion defined at every label. We then compare its values on the lattice with the exact particle motion. This order of operations avoids any assumption about the existence of a smooth fluid solution for random initial data.

In estimates, $C$ and $p$ denote finite constants independent of $h$, which can increase from one line to the next. Every power of $L$ is $h^{-o(1)}$.

\begin{lem}
With probability tending to $1$ we have $\|\psi\|_{C^4(\mathbb R^3)}\le L^p$ for a fixed $p$.
\end{lem}
\begin{proof}
For $j\ge1$, the derivatives $D^j\Gamma_1$ are square integrable, by smoothness at the origin and decay of order $|x|^{-1-j}$ at infinity. Scaling gives
\[
 \|D^j\Gamma_l\|_2^2=l^{1-2j}\|D^j\Gamma_1\|_2^2 .
\]
The pinned difference in the definition has norm at most $|x|\|\nabla\Gamma_l\|_2$ by integration along a segment. Consequently the expected squared $H^6$ norm of the cutoff potential is bounded by a fixed power of $L$, by the product rule and integration over its support. These derivative calculations hold first in mean square, hence for weak derivatives by testing against smooth functions. Sobolev embedding in dimension $3$ and Markov's inequality give the result.
\end{proof}

Work on this event until the end of Section 5. We extend the background motion to all labels, including the exterior vacuum. Write
\[
 k(r)=\frac{4\pi}{r^3}\int_0^r s^2\rho_L(s)\,ds,\qquad
 Y(t,q)=A(t,k(|q|))q ,
\]
using radial notation for the density and $k(0)=1$. The map $r\to k(r)$ is nonincreasing, since $rk'=4\pi\rho_L-3k\le0$. The radial and tangential derivatives of $Y$ are respectively $A+rA_k k'$ and $A$. They are bounded above and bounded away from zero uniformly up to $T_1$. Thus $Y$ is uniformly bi-Lipschitz. Its spatial derivatives of orders $1$ through $3$ are bounded by $CL^p$, by the formula for $k$ and smooth dependence of $A$ on $k$.

For $K(z)=z/|z|^3$ write
\[
 {\cal F}(X)(q)=\int K(X(p)-X(q))\rho_L(p)\,dp .
\]
The shells of $Y$ keep their order. By the shell calculation, $Y''={\cal F}(Y)$ at every label. In the core the acceleration field as a function of the current position $x$ is $-x/a^3$.

\begin{prop}
For $0\le t\le T_1$ the map
\[
 X(t,q)=Y(t,q)-\varepsilon b(t)\nabla\psi(q)
\]
is uniformly bi-Lipschitz, agrees with the prescribed data at time $0$ to first time derivative, and satisfies
\[
 \sup_{t,q}|X''(t,q)-{\cal F}(X)(t,q)|\le C\varepsilon^2 L^p
\]
where $q$ ranges over the support of $\rho_L$.
\end{prop}
\begin{proof}
Put $u=-b\nabla\psi$. The Lipschitz bound follows from $\varepsilon\|Du\|_\infty=o(1)$ and the bounds on $Y$. In the Taylor expansion of $K$ the second order error is bounded by
\[
 C\varepsilon^2 |p-q|^{-4}|u(p)-u(q)|^2
 \le C\varepsilon^2 L^p |p-q|^{-2}.
\]
Integration gives the claimed order. It remains to identify the linear term.

In physical coordinates the displacement is
\[
 w(x)=u(Y^{-1}(x))=\nabla_x\big(-ab\psi(x/a)\big)
\]
because the support is strictly inside the homogeneous core. Under the displacement $x\to x+\lambda w(x)$ the derivative at $\lambda=0$ of the transported density is
$-(\rho/a^3)div\,w$. This follows by testing the density against a smooth function. The field of a density $d$ is $-4\pi\nabla\Delta^{-1}d$, with the inverse given by convolution with $\Gamma$. Hence the field variation at a fixed point is
\[
 \frac{4\pi\rho}{a^3}\nabla\Delta^{-1}div\,w=\frac{3}{a^3}w .
\]
The identity holds everywhere since $w$ is a compactly supported gradient. The calculation is also pointwise, since the displaced smooth densities depend differentiably on $\lambda$ on a common compact set and the force kernel is locally integrable.

Moving the observation point adds $-w/a^3$ on the support of $w$ and zero elsewhere. We obtain the first variation $2u/a^3=u''$ in label coordinates. This proves the estimate.
\end{proof}

The contribution from moving the observation point matters. Keeping only the change in density would give a coefficient $3$ in the equation for $b$ in place of $2$.

\section{From the integral to the particles}

There is a difficulty with replacing the integral by a sum. The integral of the absolute value of the kernel over a cell of side $h$ containing the origin is of order $h$. A position error of this size could bring neighbors together. We need the cancellation of the leading term.

\begin{lem}
For $X$ of Section $3$, uniformly in the labels $q_i$ and for $0\le t\le T_1$, we have
\[
 \left|\sum_{j\ne i}m_jK(X(t,q_j)-X(t,q_i))
                  -{\cal F}(X)(t,q_i)\right|\le Ch^2 L^p .
\]
This estimate includes particles in the taper.
\end{lem}
\begin{proof}
Fix $q=q_i$ and suppress time. With $\chi$ a smooth radial cutoff equal to one near zero and supported in the unit ball, subtract
\[
 \rho_L(q)\chi(z)K(DX(q)z)
\]
from the integrand $\rho_L(q+z)K(X(q+z)-X(q))$. The subtracted integral vanishes by oddness, as does the punctured sum on the whole grid $h\mathbb Z^3$. We may take the whole grid since the original density extends by zero smoothly.

Call the difference $r(z)$. For $0<|z|\le1$ it satisfies
\[
 |D^j r(z)|\le CL^p |z|^{-1-j},\qquad 0\le j\le2 .
\]
Indeed $X(q+z)-X(q)-DX(q)z$ and its first $2$ derivatives are bounded by $CL^p |z|^{2-j}$. In taking differences of kernel derivatives one can integrate along the segment between the $2$ arguments. This segment stays at distance at least $c_0|z|$ from zero, since $DX$ is symmetric uniformly positive definite, as follows from the radial formula for $Y$ and the small perturbation. Use $|D^jK(v)|\le C_j|v|^{-2-j}$ up to order $3$, and the product rule for the density. Outside the unit ball the $2$ derivatives are bounded by $CL^p$ on a set of polynomial volume.

The central cube costs $O(h^2L^p)$. On any other cube of center $z$ with $|z|\le1$, the midpoint error is bounded by $Ch^5L^p |z|^{-3}$, since the linear term integrates to zero. Summing costs at most one extra logarithm. The outer cubes contribute $O(h^2L^p)$ after increasing $p$.
\end{proof}

Linear perturbation theory for gravitational particle lattices is developed by Marcos et al. \cite{Marcos}. Here we need a uniform estimate for the actual finite cloud, including its edge, and for the velocities as well as the positions.

\begin{thm}
With probability tending to $1$, the exact particle trajectories exist without collisions on $[0,T_1]$ and satisfy
\[
 \max_{0\le j\le2}\ \sup_{i,t}
 |\partial_t^j(x_i(t)-X(t,q_i))|\le h^{3/2-o(1)} .
\]
In particular, the absolute trajectory error is smaller than the mesh.
\end{thm}
\begin{proof}
Write $e(t)=\max_i|x_i(t)-X(t,q_i)|$. Work until the first time $e$ reaches $c_0h/4$, with $c_0$ a lower Lipschitz constant for $X$. All pair distances along the interpolation between the $2$ configurations are at least $c_0|q_i-q_j|/2$. Therefore the force difference is bounded by
\[
 C e(t)\sum_{j\ne i}\frac{h^3}{|q_j-q_i|^3}
 \le C L e(t).
\]
Here the coefficient really is $CL$, since the density and lower Lipschitz bound are uniform and the outer radius is $O(L^2)$.

The $2$ preceding estimates bound the residual by $d_h=C(h^2+\varepsilon^2)L^p$. The initial errors vanish, so
\[
 e(t)\le\int_0^t(t-s)(CL e(s)+d_h)\,ds
 \le \frac{d_h}{CL}\big(\cosh(t\sqrt{CL})-1\big).
\]
The second inequality follows by iteration, or by comparison with the scalar equation $z''=CLz+d_h$ with zero data. Since $T_1$ is fixed, the exponential factor is $h^{-o(1)}$. Thus $e\le h^{3/2-o(1)}=o(h)$ and the stopping time cannot occur. For each fixed mesh the separation bound allows continuation through $T_1$. The acceleration estimate follows from $CL e+d_h$ and the velocity estimate by integration.
\end{proof}

Keeping the equation of second order is helpful. A bound exponential in $L$ in place of $\sqrt L$ would entail a restriction on the observation time in this argument.

\section{The turnaround test}

The approximation is very accurate for positions. A difference quotient loses a factor $1/h$, so the accuracy obtained directly for gradients is insufficient. We explain how to recover the needed precision after averaging.

Use $\langle g\rangle_B=|B|^{-1}\int_B g$ and write $F=D_q X_h$. The derivative is taken on each tetrahedron. In the core containing the test balls we have
\[
 X_h(t,q)=a(t)q-\varepsilon b(t)\nabla\psi(q)+E_h(t,q).
\]
By the preceding theorem and linear interpolation, for $0\le j\le2$,
\[
 \|\partial_t^j E_h\|_\infty\le h^{3/2-o(1)},\qquad
 \|D_q\partial_t^j E_h\|_\infty\le h^{1/2-o(1)} .
\]
Indeed the interpolation errors of the smooth comparison map are at most $CL^p h^2$ and $CL^p h$, respectively, by Taylor expansion on the finitely many tetrahedron shapes. For interpolation of the nodal error use the supremum bound and its quotient by $h$. In particular $X_h$ differs from $a(t)q$ by a map of Lipschitz constant $o(1)$ on the convex region $|q|\le L^2-2L$. This proves injectivity and positivity of the determinants there.

\begin{lem}
Uniformly over the test balls and $0\le t\le T_1$, we have, with $I_3$ the identity matrix,
\[
 S_h=\frac{a'}a I_3
       -\varepsilon\left(\frac ba\right)'\langle D^2\psi\rangle_B
       +o(\varepsilon).
\]
The error and its first time derivative are $o(\varepsilon)$ on the events of Section $3$.
\end{lem}
\begin{proof}
Write $F=aI_3+H$. By change of variables, with $sym(C)=(C+C^t)/2$,
\[
 S_h=\frac{sym\langle F' F^{-1}\det F\rangle_B}{\langle\det F\rangle_B}.
\]
In particular its trace is the logarithmic volume derivative. Subtract $(a'/a)I_3$ inside the average of $F'F^{-1}$ and use
\[
 F'F^{-1}-(a'/a)I_3=(H'-(a'/a)H)F^{-1}.
\]
In this expression we can replace $F^{-1}$ by $a^{-1}I_3$ and the normalized weight by $1$ at cost $O(h^{1-o(1)})$ in the result. Indeed the errors are products of $2$ terms of order $h^{1/2-o(1)}$, also after one time derivative.

For the linear terms, integration over the boundary gives
\[
 |\langle D_q\partial_t^j E_h\rangle_B|
 \le \frac3R\|\partial_t^j E_h\|_\infty
 \le 3Lh^{3/2-o(1)}.
\]
There are no interior jumps of the interpolated functions. Both errors are $o(h^{3/4})$, leaving exactly the claimed Hessian term.
\end{proof}

Initially all the tested volumes increase. Since $(a'/a)'=-1/a^3-(a'/a)^2$ is at most $-1/8$ and the perturbative terms tend to zero uniformly, $S_h$ decreases strictly in the order of symmetric matrices throughout the interval, with probability tending to one. At $T_1$ it is negative definite. Thus each test detects a genuine first reversal. In the directional version it detects the time when the last positive eigenvalue disappears.

\begin{thm}
For $c>0$, set $t_h(c)=T-\varepsilon c b'(T)/(3|a''(T)|)$. With probability tending to $1$ we have
\[
 \frac{3a(T)}{\varepsilon b'(T)} S_h(t_h(c),q,R)
       =cI_3-3\langle D^2\psi_l\rangle_{B(q,R)}+o(1),
\]
uniformly over all bulk labels and radii $1/L\le R\le L$. The conclusion holds for every fixed $\theta\in[0,1]$.
\end{thm}
\begin{proof}
Taylor expansion gives $a'(t_h(c))=\varepsilon c b'(T)/3+O(\varepsilon^2)$ and $(b/a)'(T)=b'(T)/a(T)$. The Hessian is bounded by $L^p$ and the cutoff is identically one on the balls. Substitute in the lemma.
\end{proof}

This is the mechanical step in the argument. Contraction of volume tests the trace against $c$, while contraction in all mean principal directions tests the smallest eigenvalue against $c/3$. In particular these thresholds follow from the same observation time.

\section{Brownian motion in inverse mass}

Let $s=R^{-3}$, so that as we decrease the radius we run forward in $s$. For each center $q$ introduce the normalized indicator
\[
 g_{q,s}=\frac{{\bf 1}_{B(q,s^{-1/3})}}{\sqrt{\rho}\,|B(q,s^{-1/3})|},
 \qquad g_{q,0}=0.
\]
The scalar product of $2$ such indicators with the same center is particularly simple. Since the balls are nested and $\rho|B(q,R)|=R^3$, we have
\[
 \langle g_{q,s},g_{q,t}\rangle=\min(s,t).
\]
In particular $B_s(q)=W(g_{q,s})$ is a standard Brownian motion in $s$ for each fixed $q$, taking the continuous version. The Markov property for white noise averaged over concentric balls is classical. Musso and Sheth \cite{MS} state it explicitly for the real space top-hat filter at spectral index $0$. For an earlier calculation with Poisson points see Epstein \cite{Ep}.

We need the same calculation with the derivatives kept separate. Let $P_{ij}=\partial_i\partial_j\Delta^{-1}$ be the bounded operator on $L^2(\mathbb R^3)$ with Fourier multiplier $\xi_i\xi_j/|\xi|^2$. Introduce the matrices
\[
 \mathcal T_{ij}(q,s)=W(P_{ij}g_{q,s}),\qquad
 \mathcal T^l_{ij}(q,s)=W(\eta_l*P_{ij}g_{q,s}).
\]
The second one is exactly the average of $D^2\psi_l$ over the ball for $s>0$. This follows by differentiation of the pinned formula, followed by averaging in $L^2$ of the noise kernels. Its trace is $W(\eta_l*g_{q,s})$.

\begin{lem}
For each $S<\infty$ we have
\[
 \sup_{0\le s\le S}|\mathcal T^l(q,s)-\mathcal T(q,s)|\longrightarrow0
\]
in probability as $l\to0$, with the same probability bounds for every deterministic $q$. Also $\mathcal T(q',\cdot)\to\mathcal T(q,\cdot)$ in probability in the uniform norm on this interval when $q'\to q$.
\end{lem}
\begin{proof}
Both operators in the white noise formula are contractions. For each entry the second moment of an increment is bounded by $|s-t|$, so the fourth moment is bounded by $3|s-t|^2$. The differences of $2$ processes satisfy the same estimate with a larger constant. These estimates give continuous versions and tightness by the Kolmogorov criterion. At each fixed $s$ the differences converge to zero in mean square by the approximate identity property or by continuity of translations in $L^2$. This gives convergence to zero in the uniform norm in probability. Simultaneous translation of all the centers preserves the joint law.
\end{proof}

The lemma makes no assertion about taking a spatial supremum. The next calculation is at one center, which we suppress. We use the Frobenius scalar product $Tr(AB)$ on real symmetric matrices.

\begin{prop}
Let $U$ be any linear isometry from $\mathbb R^5$ onto the symmetric traceless $3\times3$ matrices. In law we have
\[
 \mathcal T_s=\frac{B_s}{3}I_3+\sqrt{\frac{2}{15}}\,U(V_s),
\]
where $B$ and $V$ are independent standard Brownian motions in dimensions $1$ and $5$, respectively, and $B_s=Tr(\mathcal T_s)$.
\end{prop}
\begin{proof}
In the Fourier scalar product the $2$ translation phases cancel and the remaining factors from the balls are radial. We thus get the scalar covariance multiplied by an angular average,
\[
 E(\mathcal T_{ij}(s)\mathcal T_{kl}(t))
 =\min(s,t)\frac{\delta_{ij}\delta_{kl}+\delta_{ik}\delta_{jl}
                                      +\delta_{il}\delta_{jk}}{15}.
\]
Indeed the average of $(v\cdot u)^4$ over the unit sphere in $u$ is $|v|^4/5$, and polarization gives the displayed tensor. The trace is $B$ since $\sum_iP_{ii}=1$. It has zero covariance with each traceless coordinate at all pairs of times. On the traceless space the covariance is $2\min(s,t)/15$ times the scalar product. Gaussianity proves the assertion.
\end{proof}

Thus one Brownian coordinate measures volume change and the $5$ others measure shear. Six-dimensional random walks for three-dimensional deformation tensors appear in Chiueh and Lee \cite{CL} and Sandvik et al. \cite{Sandvik}. Here the matrix occurs in a limit of physical rates of strain with averaging over ordinary balls.

\section{The mass law and close pairs}

Fix $c>0$. At one center use the limiting matrix process to define
\[
 \tau_c=\inf\{s\ge0:B_s\ge c\},\qquad
 \sigma_c=\inf\{s\ge0:3\lambda_{\min}(\mathcal T_s)\ge c\}.
\]
An infinite time has reciprocal zero. The inequality $\tau_c\le\sigma_c$ follows by averaging the eigenvalues. We first explain why the mechanical estimates determine the probabilities of these $2$ events.

\begin{lem}
For either $H_s=B_s$ or $H_s=3\lambda_{\min}(\mathcal T_s)$ and each $S>0$, the law of $\max_{0\le s\le S}H_s$ has no atoms in $(0,\infty)$.
\end{lem}
\begin{proof}
Write $B_s=(s/S)B_S+\beta_s$ on this interval. The Gaussian bridge $\beta$ and the shear process are jointly independent of $B_S$. Conditional on both, the maximum has the form $\max_s(f(s)+(s/S)B_S)$, with $f$ continuous and $f(0)=0$. Whenever the maximum is positive it is attained at a strictly positive time. Increasing $B_S$ then strictly increases the maximum. A positive prescribed value is possible for at most one value of $B_S$, which has a density.
\end{proof}

Write $A_h=\sum_i m_i$ for the total mass. We next pass from one label to a large cloud, using the same white noise for both the particles and the limiting variables.

\begin{thm}
At fixed $c,m>0$ the $2$ empirical mass fractions satisfy, in probability,
\[
 \begin{split}
 \frac1{A_h}\sum_i m_i{\bf 1}_{\{M_h(q_i,c)\ge m\}}&\longrightarrow
       P(\tau_c\le1/m),\\
 \frac1{A_h}\sum_i m_i{\bf 1}_{\{M_h^{(3)}(q_i,c)\ge m\}}&\longrightarrow
       P(\sigma_c\le1/m).
 \end{split}
\]
The assertion holds also for any fixed finite intersection of such tests at the same label, using the same matrix process for all the tests on the right.
\end{thm}
\begin{proof}
For large $n$ we have $L^{-3}<m<L^3$. For a bulk label, the radii of interest correspond to $L^{-3}\le s\le1/m$. The averages depend continuously on the radius by integration, so the supremum defining a positive mass is attained. By the last theorem of Section 5 the volume condition is the test $Tr(\mathcal T^l)\ge c$ up to an additive error tending uniformly to zero on events of probability tending to one. The directional condition has the same description with $3\lambda_{\min}$, by the Lipschitz bound for eigenvalues.

By the preceding section we can replace $\mathcal T^l$ by $\mathcal T$ in the maximum for each label with an error tending to zero in probability. Extending the interval to $s=0$ has the same property by continuity. The absence of atoms now gives
\[
 \sup_{q_i\ {\rm bulk}} E\big(|J_h(q_i)-J(q_i)|\big)\longrightarrow0 ,
\]
where $J_h$ is the particle indicator and $J$ the corresponding limiting first passage indicator. Indeed the probability bounds for the field comparisons and for a maximum near $c$ are independent of the chosen center. For finite intersections sum the individual error probabilities. The omitted labels have negligible mass.

It remains to average $J(q_i)$. For $A>0$ let $J_A(q)$ be its conditional expectation given the noise in $B(q,A)$. The mean absolute error is independent of $q$ and tends to zero as $A\to\infty$ by martingale convergence, since the increasing balls exhaust the noise space. At separation greater than $2A$ these local conditional expectations are independent. The variance of their weighted average is thus at most
\[
 \frac1{A_h^2}\sum_i m_i\sum_{|q_i-q_j|\le2A}m_j
       \le \frac{C(2A+h)^3}{A_h}.
\]
Take $h\to0$ first and then $A\to\infty$. This proves convergence even in mean absolute error.
\end{proof}

The first limit can now be evaluated by reflection.

\begin{cor}
The limiting volume mass has law $Z^2/c^2$ for $Z$ standard normal. We have
\[
 F_c(m)=2\overline\Phi(c\sqrt m)
       =\int_m^\infty\frac{c}{\sqrt{2\pi y}}e^{-c^2y/2}\,dy
\]
for every $m>0$.
\end{cor}
\begin{proof}
At time $S=1/m$ a Brownian path ending above $c$ has necessarily crossed $c$. Reflecting the part after its first hit of $c$ pairs these paths with the paths that crossed $c$ and ended below it. The strong Markov property and symmetry preserve the probability under reflection. Hence $P(\tau_c\le S)=2P(B_S\ge c)$. The remaining formulas follow from normal scaling.
\end{proof}

This proves Theorem A, including its particle assertion by Section 4. In the usual white-noise normalization the variance at mass $m$ is $1/m$. The formula is the Press-Schechter mass fraction for this variance and threshold $c$. Dividing its density by $m$ to count objects would require an interpretation of the masses as a decomposition into objects.

There is also a simple description of the time dependence. For $0<c_1<c_2$, the strong Markov property gives $\tau_{c_2}-\tau_{c_1}$ independent of $\tau_{c_1}$ and distributed as $\tau_{c_2-c_1}$. In particular the limiting inverse masses at a tagged bulk particle have the finite-dimensional laws of a stable subordinator of index $1/2$, with
\[
 E(e^{-\lambda\tau_c})=e^{-c\sqrt{2\lambda}},\qquad \lambda>0.
\]
For example, stop the exponential martingale $\exp(\sqrt{2\lambda}B_s-\lambda s)$ at $\tau_c\wedge t$ and let $t\to\infty$, using bounded convergence. The history of one tag alone does not determine the membership of a group.

There is an interesting precedent in dimension $1$. For the inviscid Burgers equation with Brownian initial velocity, Bertoin \cite{Bertoin} relates the increments of the inverse Lagrangian map in space to first passage of Brownian motion with drift. Valageas \cite{Val} obtains the exact Press-Schechter mass function for shocks in the two-sided Brownian model. Here we vary the threshold at a fixed particle and measure the mass in marked balls.

\subsection*{Counting close pairs}

Let us try to do the same experiment without any tetrahedra. Mark in red the particles with labels in $B=B(q,R)$. On a film of the explosion we can follow the red particles and count how many pairs of them are close to one another. We would expect this count to be smallest when the volume is largest.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \offset/\size/\dist/\height/\captiontext in {0/1.26/.57/.52/{Earlier},7.5/1.56/1.04/.32/{Later}}{
\begin{scope}[shift={(\offset,0)}]
 \draw[blue!40!gray,fill=blue!2] (0,0) circle (\size);
 \foreach \ang in {43,78,113,149,186,222,258,306} {
  \fill[blue!50!black] (\ang:{.87*\size}) circle (1.45pt);
  \fill[blue!50!black] ({\ang+19}:{.56*\size}) circle (1.45pt);}
 \fill[black] (0,0) circle (2pt);
 \draw[red!70!black,dashed,fill=red!4] (\dist,0) ellipse ({.65*\height} and {\height});
 \foreach \dx/\dy in {-.32/.44,.16/.65,.26/-.56,-.30/-.48,.41/.04,-.10/.02}
   \fill[red!80!black] ({\dist+\height*\dx},{\height*\dy}) circle (1.6pt);
 \node[font=\small] at (0,-1.90) {\captiontext};
\end{scope}}
\draw[->,thick,gray] (2.05,0) to node[midway,above,black,font=\small] {same red particles} (5.15,0);
\end{tikzpicture}
\end{center}

The drawing exaggerates the effect. All the red particles have moved outward, including the one nearest the center. The distances between them have decreased.

There are now $2$ radii. The radius $R$ in label space tells us how much matter we marked in red. The radius $r$ in physical space tells us what we mean by close. We shall keep $r$ fixed for a given mesh and vary $R$ to find the mass.

Here is a preliminary calculation. Distribute a unit mass uniformly in a region of volume $V$. For $2$ independent samples the probability of a separation at most $r$ is asymptotic to $4\pi r^3/(3V)$. If we halve the volume, we double the leading probability. Let us see what becomes of this observation for a deformed ball.

\begin{prop}
Let $X$ be a smooth injective deformation of a ball $B$, with $J=\det DX$ bounded above and bounded away from zero, $J>0$. For independent uniform labels $p,q$ in $B$, put $V=|X(B)|$ and
\[
 Q=\lim_{r\downarrow0}\frac{P(|X(q)-X(p)|\le r)}{4\pi r^3/3}.
\]
The limit exists and satisfies
\[
 VQ-1=\frac{1}{2|B|^2}\int_{B\times B}
            \frac{(J(q)-J(p))^2}{J(q)J(p)}\,dq\,dp ,
\]
with equality $VQ=1$ precisely when $J$ is constant.
\end{prop}
\begin{proof}
The density $f$ of the image of a uniform label is $1/(|B|J(q))$ at $X(q)$ and zero off $X(B)$. The ratio in the limit is the average, over $|z|\le r$, of $\int f(x)f(x+z)\,dx$. Translation is continuous in $L^2$, so
\[
 Q=\int f^2=\frac1{|B|^2}\int_B\frac{dq}{J(q)},\qquad V=\int_B J(q)\,dq .
\]
Multiply the integrals and average the $2$ expressions obtained by interchanging $p,q$.
\end{proof}

The correction is quadratic in the variation of $J$. This is a good reason to expect agreement to first order around a uniform expansion. We still have to justify passing to a finite set of particles, with a measuring distance tending to zero, and taking a time derivative.

An ordinary count jumps whenever a pair crosses the prescribed distance. To be able to differentiate, we give a pair less weight as it approaches the boundary of the measuring ball. For example, take $\varphi(z)$ proportional to $(1-|z|^2)_+^4$, where $s_+=\max(s,0)$. Related sums for independent samples occur in the estimation of $\int f^2$, as in Gin\'e and Nickl \cite{GN}. Here we have correlated trajectories and a fixed set of labels.

\begin{defn}
Fix a radial function $\varphi\ge0$ of class $C^3$ supported in the unit ball of $\mathbb R^3$, with integral $1$. For a bulk ball $B=B(q,R)$ of Section $2$ with $n_B$ lattice labels, put $r=\sqrt h$ and
\[
 P_{B,h}(t)=\frac{(h/r)^3}{n_B}
 \sum_{\substack{q_i,q_j\in B\\ i\ne j}}
 \varphi\left(\frac{x_i(t)-x_j(t)}r\right).
\]
We call this the weighted count of close pairs. We count ordered pairs and keep the marked labels fixed throughout the motion.
\end{defn}

The factor in front of the sum is constant in time. It makes the leading term $1$ at time zero. We use only particle positions in this measurement. In particular there is no change in the force between close neighbors.

Write $V_{B,h}(t)=|X_h(t,B)|$ for the volume of Section 2. Denote the time of its maximum on $[0,T_1]$ by $\tau_{B,h}^{\rm vol}$. We have the following comparison.

\begin{thm}\label{close}
In the experiment of Section $2$, with probability tending to $1$, every bulk ball has $P_{B,h}>0$ on $[0,T_1]$. The count decreases to a unique interior minimum at $\tau_{B,h}^{\rm pair}$ and then increases. We have
\[
 \sup_B|\tau_{B,h}^{\rm pair}-\tau_{B,h}^{\rm vol}|=o(\varepsilon).
\]
Moreover, for every fixed $c>0$,
\[
 (\log P_{B,h})'(t_h(c))=-(\log V_{B,h})'(t_h(c))+o(\varepsilon)
\]
uniformly over the same balls.
\end{thm}
\begin{proof}
Work on the events of Sections 3-5. In the region occupied by the tested labels we have
\[
 x_i(t)=a(t)q_i-\varepsilon b(t)\nabla\psi(q_i)+e_i(t),\qquad
 \max_{0\le j\le2}\sup_{i,t}|\partial_t^j e_i(t)|\le h^{3/2-o(1)} ,
\]
with $\|\psi\|_{C^4}\le L^p$. As before the fixed power $p$ may increase during the estimates.

For a pair put $z=(q_i-q_j)/r$ and $y=(x_i-x_j)/r$. Only $|z|\le C$ can contribute since $a$ is bounded below by a positive constant and
\[
 |x_i-x_j|\ge (a-C\varepsilon L^p)|q_i-q_j|-2\sup_k|e_k|.
\]
For these pairs we have, in $C^2[0,T_1]$,
\[
 y=az+O(\varepsilon L^p+h^{3/2-o(1)}/r).
\]
The same error bound applies when replacing $\varphi(y)$ by $\varphi(az)$, including the first $2$ time derivatives. The number of terms per label is $O((r/h)^3)$.

If $q_i$ is farther than $Cr$ from the boundary of $B$, the sum over $j$ for the comparison motion is a full lattice sum in $z$ with mesh $h/r$, omitting zero. Integration over mesh cubes gives error $O(h/r)$ for a uniformly Lipschitz integrand of bounded support. Omitting zero costs $O((h/r)^3)$. The proportion of boundary labels is $O((r+h)/R)$ by the same cube comparison, and their normalized sums are bounded. Thus
\[
 P_{B,h}=\int\varphi(az)\,dz+O\left(\varepsilon L^p+
 \frac{h^{3/2-o(1)}}r+\frac hr+\frac{r+h}R\right)
 =a^{-3}+o(1)
\]
in $C^2[0,T_1]$, uniformly since $R\ge1/L$. It follows that
\[
 (\log P_{B,h})''=\frac3{a^3}+3\left(\frac{a'}a\right)^2+o(1).
\]
This is bounded below by a positive constant. The logarithmic derivative is negative at zero and positive at $T_1$. This proves the assertion about the minimum.

The last approximation to the count would be too rough to locate the minimum on the time scale $\varepsilon$. Even the fraction of labels near the boundary can be much larger than $\varepsilon$. The gain comes from the small relative velocities near maximum expansion.

Indeed, restrict attention to times with $|a'|\le\varepsilon L^k$, for any fixed $k>0$. Put $A_i=a'I_3-\varepsilon b'D^2\psi(q_i)$. Linearizing $\nabla\psi$ at $q_i$ gives
\[
 y'=A_i z+O(\varepsilon r L^p+h^{3/2-o(1)}/r).
\]
Both errors are $o(\varepsilon)$ since $r=\sqrt h$. Now $|A_i|\le C\varepsilon L^p$, so
\[
 \nabla\varphi(y)\cdot y'=\nabla\varphi(az)\cdot A_i z+o(\varepsilon).
\]
The lattice and boundary errors for this last integrand are $O(\varepsilon L^p(h/r+(r+h)/R))=o(\varepsilon)$. Integration by parts gives
\[
 \int_{\mathbb R^3}\nabla\varphi(az)\cdot A_i z\,dz=-a^{-4}Tr A_i .
\]
In averaging over $i$, the cube comparison replaces $D^2\psi(q_i)$ by $\langle D^2\psi\rangle_B$ with error $O(L^p(h+h/R))$. The error in $P_{B,h}=a^{-3}+o(1)$ tends to zero faster than any inverse power of $L$. Dividing and using Section 5 gives
\[
 \begin{split}
 (\log P_{B,h})'&=-3a'/a+\varepsilon(b'/a)\langle\Delta\psi\rangle_B+o(\varepsilon),\\
 (\log V_{B,h})'&=\phantom{-}3a'/a-\varepsilon(b/a)'\langle\Delta\psi\rangle_B+o(\varepsilon).
 \end{split}
\]
The sum is $o(\varepsilon)$ since $b'/a-(b/a)'=ba'/a^2$. The times $t_h(c)$ lie in the stated range for small $h$. So do all the volume maxima, on taking $k$ large enough, by setting the volume rate equal to zero in the estimate of Section 5. At each such maximum the logarithmic pair rate is therefore $o(\varepsilon)$. The uniform positive lower bound on its derivative gives the claimed time difference by the mean value theorem.
\end{proof}

\subsection*{How much matter have we marked?}

For each bulk label put
\[
 M_h^{\rm pair}(q,c)=\sup\{R^3:1/L\le R\le L,\ P_{B(q,R),h}'(t_h(c))\ge0\},
\]
with the zero conventions of Section 2. A ball qualifies as soon as its count has passed through the minimum. The list of red particles changes in jumps with $R$, so we keep the supremum even if the last radius is missing.

\begin{thm}\label{pairmass}
For fixed $c,m>0$ the mass fraction with $M_h^{\rm pair}(q_i,c)\ge m$ converges in probability to $2\overline\Phi(c\sqrt m)$. The mass fraction of labels for which the $2$ tests $M_h^{\rm pair}\ge m$ and $M_h\ge m$ disagree tends to zero in probability. In fact
\[
 \frac1{A_h}\sum_i m_i
 {\bf1}_{\{|M_h^{\rm pair}(q_i,c)-M_h(q_i,c)|>\eta\}}\longrightarrow0
\]
in probability for every $\eta>0$.
\end{thm}
\begin{proof}
Fix $0<\delta<c$. The gap between $t_h(c)$ and each of $t_h(c\pm\delta)$ is a fixed positive multiple of $\varepsilon$. By Theorem \ref{close}, with probability tending to one, every ball whose volume has turned by the earlier time has passed the pair test by $t_h(c)$. Every ball passing this test has its volume maximum by the later time. Taking suprema yields
\[
 M_h(q,c+\delta)\le M_h^{\rm pair}(q,c)\le M_h(q,c-\delta)
\]
simultaneously for all labels. The same inequalities hold with $M_h(q,c)$ in the middle. At threshold $m$ the limiting difference between the $2$ outer fractions is $F_{c-\delta}(m)-F_{c+\delta}(m)$. Let $\delta$ decrease to zero to obtain both threshold assertions.

Take a finite grid on $[0,K]$ of mesh less than $\eta$. Two masses in this interval differing by more than $\eta$ disagree at some positive grid threshold. The total fraction of such disagreements tends to zero. The remaining exceptional fraction is bounded by the sum of the $2$ tail fractions at $K$. Their limits tend to zero as $K$ increases.
\end{proof}

There is even a version using just $2$ snapshots of the marked particles. Take the second at $t_h(c)+h$. Use the sign of the difference
\[
 P_{B,h}(t_h(c)+h)-P_{B,h}(t_h(c))
\]
in the mass test. The result is unchanged. Indeed the count decreases up to its minimum and increases afterwards. A positive difference puts the minimum before the second snapshot, and a negative difference puts it after the first. In the case of equality the minimum is between them. Since $h=o(\varepsilon)$, the same $2$ outer bounds apply to the new scan. This argument uses the three-dimensional positions at both times.

\section{Contraction in 3 directions}

We turn to $F_c^{(3)}(m)=P(\sigma_c\le1/m)$. It is tempting to compensate for the extra condition by adjusting the threshold. To test this idea we calculate the probability of a large mass, including the power in front of the exponential.

Write $Z=(B,V)$ for standard Brownian motion in $\mathbb R^6$, $e_1=(1,0)$ for the unit vector on the first axis, and set
\[
 g(u)=-\sqrt{6/5}\,\lambda_{\min}(U(u)),\qquad
 K=\{(z,u)\in\mathbb R\times\mathbb R^5:z\ge g(u)\}.
\]
Indeed $3\lambda_{\min}(\mathcal T_s)=B_s-g(V_s)$. The set $K$ is a closed convex cone with nonempty interior. It lies inside $z\ge |u|/\sqrt5$. To see this, put $d=-\lambda_{\min}(U(u))$. Adding $d$ to each of the $3$ eigenvalues produces numbers in $[0,\infty)$ of sum $3d$, so the sum of their squares is at most $9d^2$. Subtracting $3d^2$ gives $|u|^2\le6d^2$.

For $y=(z,u)$ let
\[
 p(y)=P\big(y+Z_v-ve_1\in K\text{ for some }v\ge0\big).
\]
This is a fixed hitting probability, independent of the mass and the observation time.

\begin{lem}
With $x=c\sqrt m$ we have the exact formula
\[
 F_c^{(3)}(m)=\frac{e^{-x^2/2}}{(2\pi)^3x^6}
      \int_{\mathbb R^6} e^{-z-|y|^2/(2x^2)}p(y)\,dy
\]
for the limiting mass fraction.
\end{lem}
\begin{proof}
Scaling gives the event $Z_t-xe_1\in K$ for some $0<t\le1$. Put $r=1/t$ and multiply by $r$. The process $rZ_{1/r}$ on $r\ge1$ has the law of Brownian motion on this interval, since it is centered Gaussian with covariance $\min(r,r')I_6$. The probability in question is therefore
\[
 P\big(Z_r-xre_1\in K\text{ for some }r\ge1\big).
\]
Condition on $Z_1=xe_1+y/x$. At $r=1+v/x^2$, multiply the difference by $x$. Independent increments and scaling give the process $y+Z_v-ve_1$ in law. The conditional probability is $p(y)$. The density of $Z_1$ and the Jacobian $x^{-6}$ give the formula.
\end{proof}

The remaining point is to justify dropping the small Gaussian term inside the integral. The geometry of $K$ supplies the needed bound in all $5$ transverse directions.

\begin{thm}
For $x=c\sqrt m\to\infty$ we have
\[
 F_c^{(3)}(m)=C x^{-6}e^{-x^2/2}\big(1+O(x^{-2})\big),\qquad
 C=\frac1{(2\pi)^3}\int_{\mathbb R^6} e^{-z}p(y)\,dy ,
\]
where $0<C<\infty$.
\end{thm}
\begin{proof}
At the starting point $y=(z,u)$ choose a unit vector $w$ with $w\cdot u=|u|$. The cone is contained in the half-space $z'\ge w\cdot u'/\sqrt5$. Projecting onto the linear functional $z'-w\cdot u'/\sqrt5$ gives a Brownian motion of variance rate $6/5$ and drift $-1$. Therefore
\[
 p(z,u)\le \min\left(1,\exp\left(\frac53(z-|u|/\sqrt5)\right)\right).
\]
Indeed, for a negative initial value, the exponential of $5/3$ times this projected process is a martingale. Stop at the first hit of zero or at a fixed time, then let that time tend to infinity.

Putting $r=z-|u|/\sqrt5$ gives
\[
 e^{-z}p(z,u)\le e^{-|u|/\sqrt5}\min(e^{-r},e^{2r/3}).
\]
The right hand side is integrable with all polynomial moments. Also $p=1$ on $K$, giving strict positivity. Use $0\le 1-e^{-a}\le a$ for $a\ge0$ in the lemma to get the stated error.
\end{proof}

This proves Theorem B. For comparison, integrating the normal tail by parts gives $F_c(m)\sim\sqrt{2/\pi}\,x^{-1}e^{-x^2/2}$. Consequently
\[
 \frac{F_c^{(3)}(m)}{F_c(m)}
       \sim C\sqrt{\frac{\pi}{2}}\,x^{-5}.
\]
Changing $c$ by a constant factor other than $1$ changes the exponential rate. Keeping $c$ fixed leaves a discrepancy of $5$ powers of $x$. These are precisely the $5$ independent coordinates of the shear.

At the other end of the distribution we encounter an eigenvalue of a quite different kind. To miss the threshold, the six-dimensional Brownian motion starting at $-ce_1$ must stay in the open cone $\mathbb R^6\setminus K$ up to time $1/m$. Let
\[
 D=\{(z,u)\in S^5:z<g(u)\}
\]
and let $\lambda_1(D)$ be the first Dirichlet eigenvalue of $-\Delta_{S^5}$ on $D$. It has the variational description
\[
 \lambda_1(D)=\inf_{0\ne f\in C^\infty_c(D)}
        \frac{\int_D|\nabla_{S^5} f|^2}{\int_D |f|^2}.
\]
In particular enlarging the domain cannot increase the eigenvalue.

\begin{thm}
For $x=c\sqrt m\downarrow0$ we have
\[
 1-F_c^{(3)}(m)\sim C_0 x^\alpha,\qquad
 \alpha=\sqrt{4+\lambda_1(D)}-2,\qquad 0.21<\alpha<0.46 ,
\]
where $C_0$ is a strictly positive finite constant.
\end{thm}
\begin{proof}
In polar angle $t$ measured from $-e_1$, write $(z,u)=(-\cos t,\omega\sin t)$ with $\omega\in S^4$. Then $D$ is given by $t<\pi/2+\arctan g(\omega)$, including the pole. This is a connected Lipschitz domain since the least eigenvalue is Lipschitz. In particular it is regular for the Dirichlet problem. By Brownian scaling we need the probability of staying in its cone up to time $x^{-2}$ starting at $-e_1$. The cone exit theorem of DeBlassie \cite{DeB}, in the form of Ba\~nuelos and Smits \cite[Corollary 1]{BS}, gives the stated power law. In dimension $6$ the positive homogeneity degree of the first harmonic mode satisfies $\alpha(\alpha+4)=\lambda_1(D)$.

We give elementary bounds to indicate the size of the effect. The other $2$ eigenvalues of $U(u)$ sum to $d=-\lambda_{\min}(U(u))$, so $|u|^2\ge d^2+d^2/2$. Together with the earlier bound this gives $|u|/\sqrt5\le g(u)\le 2|u|/\sqrt5$. Thus $D$ contains the cap of radius $t_1=\pi/2+\arctan(1/\sqrt5)$ and is contained in the cap of radius $t_2=\pi/2+\arctan(2/\sqrt5)$.

For a cap, the first eigenfunction is radial by positivity, simplicity and rotation invariance. For eigenvalue $p(p+4)$ a regular radial solution of $f''+4\cot(t)f'+p(p+4)f=0$ is
\[
 f_p(t)=\frac{N_p(t)}{\sin^3 t},\qquad
 N_p(t)=\sin(kt)\cos t-k\cos(kt)\sin t,\qquad k=p+2.
\]
Indeed $N_p'=(k^2-1)\sin(kt)\sin t$ and substitution proves the formula. Thus the first zero lies between $\pi/k$ and $2\pi/k$ for $p>0$. We have
\[
 N_{0.21}(t_2)>0.02,\qquad N_{0.46}(t_1)<-0.01 .
\]
For instance, use $1.9913<t_1<1.9914$, $2.3005<t_2<2.3006$ and the alternating sine and cosine series through degree $6$ with remainder at $kt-3\pi/2\in(0,0.4)$. The angle bounds follow from $\arctan a=\pi/4-\arctan((1-a)/(1+a))$ by the alternating series. Both tests are on the decreasing part of $N_p$ before $2\pi/k$. The first zero for $p=0.21$ therefore lies beyond the larger cap, and that for $p=0.46$ lies inside the smaller cap. Strict domain monotonicity on caps now gives the bounds.
\end{proof}

For the volume test, $1-F_c(m)\sim\sqrt{2/\pi}\,x$ at this same end. The directional law puts much more weight on small masses. In particular both laws give positive masses almost surely.

\subsection*{What becomes of the factor 2?}

For volume, allowing all masses above $m$ exactly doubles the probability obtained by testing $m$ alone. For the directional test write
\[
 G(x)=P(Z_1-xe_1\in K),\qquad R(x)=\frac{F_c^{(3)}(m)}{G(x)},\qquad x=c\sqrt m .
\]
Thus $G(x)$ is the probability of passing at the single mass $m$. How much can we gain by scanning? We approach the supremum as the mass tends to zero.

\begin{prop}\label{bothends}
For every $x>0$ we have
\[
 2<R(x)<\lim_{a\downarrow0}R(a)=\frac1{G(0)},\qquad
 G(0)=\frac12-\frac{\arctan\sqrt5}{2\pi}-\frac{\sqrt5}{3\pi}.
\]
At the other end $G(x)\sim C_K x^{-6}e^{-x^2/2}$ with $C_K=675\sqrt5/(32\pi)$. Thus $R(x)$ tends to $C/C_K$ as $x\to\infty$.
\end{prop}
\begin{proof}
Stop $Z_t-xe_1$ when it first reaches $K$. A hit exactly at time $1$ has probability zero since the boundary has Lebesgue measure zero. Given contact at $y$ before time $1$, the probability of ending inside $K$ is strictly less than $1/2$. Indeed, $K$ lies in the inner half-space of a supporting plane through $y$ and the remaining Gaussian increment has full support.

The same conditional probability is at least $G(0)$ since $K-y$ contains $K$. For $y\ne0$ it is strictly larger. Indeed $-y$ belongs to $K-y$ and lies outside $K$, and interior points of $K-y$ approach $-y$. The contact point is almost surely different from the vertex, since Brownian motion in dimension $6$ misses any prescribed point other than its starting point. The strong Markov property gives both inequalities. The limit at zero follows from Theorem 8.3 and continuity of $G$.

We evaluate the solid angle $G(0)$. This is the probability of $3$ positive eigenvalues in the Gaussian deformation problem of Doroshkevich \cite{Doro} and Lee and Shandarin \cite{LS}. Put $u=\omega\sin t$, $z=-\cos t$ on the unit sphere. The eigenvalues of $U(\omega)$ are the $3$ numbers
\[
 -\sqrt{2/3}\cos(\varphi+2j\pi/3),\qquad j=0,1,2,\qquad
 0\le\varphi\le\pi/3 ,
\]
with $j=0$ giving the least. In increasing order these triples run at unit speed along an arc of the unit circle in the trace zero plane. At a diagonal matrix the $3$ infinitesimal rotations give mutually orthogonal tangents, perpendicular to this arc, with lengths proportional to the absolute eigenvalue differences. Their product is proportional to $\sin(3\varphi)$ by the cosine difference formula. The coincident eigenvalues form a null set. Hence the angular weight is proportional to $\sin^4 t\,\sin(3\varphi)$.

Write $A(t)=\int_0^t\sin^4 v\,dv$. The exterior of the cone corresponds to $t<T(\varphi)=\pi/2+\arctan(2\cos\varphi/\sqrt5)$. With $a=\cos\varphi$ we obtain
\[
 \begin{split}
 \frac{3\pi}{8}(1-G(0))
 &=\frac32\int_{1/2}^1(4a^2-1)A\left(\frac\pi2+\arctan\frac{2a}{\sqrt5}\right)\,da\\
 &=\frac3{16}(\pi+\arctan\sqrt5)+\frac{\sqrt5}{8}.
 \end{split}
\]
For the last equality integrate by parts with primitive $2a^3-3a/2+1/2$. The derivative of the $A$ term is $50\sqrt5/(5+4a^2)^3$, so the remaining integral is elementary. This proves the formula at zero.

For $G$ replace $p$ in Lemma 8.1 by the indicator of $K$. Thus
\[
 (2\pi)^3 C_K=\int_K e^{-z}\,dz\,du=\int_{\mathbb R^5}e^{-g(u)}\,du .
\]
Put $A=zI_3+\sqrt{6/5}\,U(u)$. The cone becomes the positive semidefinite matrices, $z=Tr(A)/3$, and Lebesgue measure in the $6$ independent entries is
$dA=2^{-3/2}\sqrt3(6/5)^{5/2}\,dz\,du$, by the Frobenius scalar product. Write $A=3LL^t$ with $L$ lower triangular and diagonal $a,b,r>0$. The Jacobian is $3^6\cdot8a^3b^2r$ by triangular differentiation. Integrating the $6$ Gaussian factors gives
\[
 \int_{A>0} e^{-Tr(A)/3}\,dA
 =3^6\cdot8\pi^{3/2}\int_{(0,\infty)^3}a^3b^2r\,e^{-a^2-b^2-r^2}\,da\,db\,dr
 =3^6\pi^2/2 ,
\]
which gives the stated constant.
\end{proof}

Thus at small masses the factor approaches $12.55084\ldots$ How large can it be at large masses? A useful formula separates the effect of a supporting plane from that of the curvature of the cone. Put
\[
 d=g(u)-z,\qquad \Omega=\{d>0\},\qquad q=e^{-z}p,\qquad
 I_0=\int e^{-g(u)}\,du,\qquad s=3/\sqrt5.
\]

\begin{lem}\label{green}
We have
\[
 \frac C{C_K}=1+s+\frac1{sI_0}\int_\Omega q e^{-d/s}\,\Delta g(u)\,dz\,du .
\]
In particular $1+s<C/C_K<1+s+(4/5)/(1+s/9)$, giving the elementary bounds $2.3416<C/C_K<3.0379$.
\end{lem}
\begin{proof}
Choose a unit eigenvector $v$ for the least eigenvalue of $U(u)$. The linear form $a(w)=-\sqrt{6/5}\,v^t U(w)v$ satisfies $a\le g$, $a(u)=g(u)$ and
\[
 |a|^2=(6/5)|vv^t-I_3/3|^2=4/5.
\]
Thus $|\nabla g|^2=4/5$ almost everywhere. The signed height above the plane $z'=a(u')$ has drift $-1$ and variance rate $s^2=9/5$. Its probability of reaching zero from $-d$ is $e^{-10d/9}$. This gives
\[
 0<p<e^{-10d/9},\qquad 0<q<e^{-g-d/9}\qquad(d>0).
\]
Indeed testing at time $1$ gives positivity. At first contact with the plane there is positive probability of lying outside $K$, since the tangential Gaussian has full support. From such a point a new supporting plane gives a hitting probability strictly below $1$.

At the boundary $p$ tends to $1$. Indeed $p(z,u)\ge p(-de_1)$ by addition in $K$, and Brownian motion with drift enters the interior of $K$ immediately from the vertex, by scaling at small times and the zero-one law. In $\Omega$ we have $(1-\Delta)q=0$. To see this, stop ordinary Brownian motion at the first exit time $\sigma$ from a small ball about its starting point $y$. The strong Markov property and the density $\exp(-B_\sigma-\sigma/2)$ for adding the drift $-e_1$ give
\[
 q(y)=E\big(e^{-\sigma/2}q(y+Z_\sigma)\big).
\]
The exit direction is uniform and independent of $\sigma$. Averaging over the radius with a smooth weight supported away from zero gives smoothness by convolution. For radius $r$, $E(\sigma)=r^2/6$ and $E(\sigma^2)=O(r^4)$, so Taylor expansion gives the equation.

By convexity $\Delta g$ is a positive measure. We can work with this measure directly, writing $\Delta g(u)\,du$ for it. In particular integration by parts with cutoffs gives
\[
 \int e^{-g}\Delta g\,du=\int e^{-g}|\nabla g|^2\,du=\frac45 I_0.
\]
Put $H(d)=(1-e^{-d/s})_+$. Since $|\nabla d|^2=s^2$, we have in distributions
\[
 (1-\Delta)H(d)={\bf1}_{d>0}\left(1-e^{-d/s}\Delta g/s\right)-s\delta_0(d).
\]
Here the last term uses $du$ on the graph $z=g(u)$. One can first smooth $g$ by convolution. The gradients converge almost everywhere and remain bounded, and the Laplacians converge weakly on compact sets. In the term containing $\Delta g$ integrate in $z$ first, using local uniform convergence of the graphs.

Test against $q$, first replacing $d$ by $d-\eta$ with $\eta>0$ so that the test is supported inside $\Omega$. The exponential bounds remove the cutoffs at infinity. Letting $\eta\downarrow0$ and using $q=e^{-g}$ at the boundary gives the formula since $C/C_K=1+I_0^{-1}\int_\Omega q$. Substitution of the strict bounds for $q$ proves the inequalities.
\end{proof}

\subsection*{Is the factor equal to $e$?}

The first simulation below gives $2.717$ with a standard error of about $0.001$. This is a little too close to $e$ for comfort. Even if we could solve the hitting problem accurately at most points, we would need the integral on an unbounded region. We will bound this integral from both sides.

The use of a trial field and a flux goes back to the hypercircle method of Prager and Synge \cite{PrSy}. For bounds on linear functionals of finite element solutions see Paraschivoiu, Peraire and Patera \cite{PPP}. Sauer-Budge et al.\ \cite{SBHP} and Sauer-Budge and Peraire \cite{SP} obtained bounds for exact weak solutions of the Poisson and advection-diffusion-reaction equations, respectively. We need the integral of a solution on an unbounded cone. The key is to split the boundary weight between a problem and its adjoint.

Put $\beta=e^{-g(u)/2}$. By Lemma \ref{green} we have $(1-\Delta)q=0$ on $\Omega$, with boundary value $\beta^2$.

On $H^1(\Omega)$ consider the forms
\[
 S(v,w)=\int_\Omega\left(\nabla v\cdot\nabla w+\frac34 vw\right),\qquad
 A(v,w)=\frac12\int_\Omega(v_z w-vw_z),\qquad B=S+A .
\]
\begin{lem}\label{pairing}

There are unique $f,f^*$ of trace $\beta$ satisfying
\[
 B(f,\varphi)=B(\varphi,f^*)=0\qquad(\varphi\in H^1_0(\Omega)).
\]
For these solutions $q=e^{-z/2}f$ and $B(f,f^*)=\int_\Omega q$.
\end{lem}
\begin{proof}
Indeed $\beta e^{-d/2}$ is an $H^1$ extension, by the Lipschitz bound and linear growth of $g$. Subtract this extension and apply the Lax-Milgram theorem, using $B(v,v)=S(v,v)$.

We check that $q=e^{-z/2}f$. First $0\le f\le1$ by testing with the negative part and with $(f-1)_+$. For the latter test the drift term integrates to zero, being the integral of the $z$ derivative of $(f-1)_+^2/2$ after integration by parts. The zero extension of this square belongs to $W^{1,1}$. Now $e^{-z/2}f$ solves $(1-\Delta)(e^{-z/2}f)=0$ by differentiation, and has the continuous boundary values $e^{-z}$ by the exterior cone condition. Indeed at each boundary point the translate of $K$ lies outside $\Omega$.

It follows that $f-e^{z/2}q$ solves $(-\Delta+\partial_z+3/4)v=0$ with zero boundary values. It is bounded, since $e^{z/2}q=e^{-z/2}p$ and $p\le e^{-10d/9}$. Apply the maximum principle on expanding balls intersected with $\Omega$, comparing both signs with $\delta\sum_{j=1}^6\cosh(y_j/4)$, where $y=(z,u)$. This is a positive supersolution tending to infinity. Let $\delta\downarrow0$ to obtain $f=e^{z/2}q$.

We next show that $B(f,f^*)=\int_\Omega q$. Take a smooth radial cutoff $\chi_R$, equal to $1$ on the ball of radius $R$ and zero beyond $2R$, obtained by dilation. In the second argument we may use any extension of the trace. In particular
\[
 \begin{split}
 B(f,f^*)&=\lim_{R\to\infty} B(f,\chi_R\beta e^{-d/2})
          =\lim_{R\to\infty} B(f,\chi_R e^{-z/2})\\
 &=\lim_{R\to\infty}\int_\Omega(\nabla q\cdot\nabla\chi_R+q\chi_R)
   =\int_\Omega q .
 \end{split}
\]
The first limit is in $H^1$ in the second argument. For the last equality the cutoff has zero normal derivative on the cone, and $\|\Delta\chi_R\|_\infty=O(R^{-2})$. Theorem 8.2 gives integrability.

In the middle equality it matters that $A$ is antisymmetric. Replacing it by $\int v_z w$ would be valid for a zero trace test, but here the test has nonzero trace.
\end{proof}

This calculation explains why we split the exponential into $2$ equal parts. The original boundary values for the pairing were $e^{-z}$ and $1$. The second of these is not square integrable on the boundary of the cone. The split gives the same decreasing boundary value on both sides, at the price of a first derivative with opposite signs in the $2$ equations.

For the idea of reversing the drift and taking the half-sum and half-difference, compare Fannjiang and Papanicolaou \cite{FP} and Novikov, Papanicolaou and Ryzhik \cite[Section 7.1]{NPR}. For $v$ of trace $\beta$ and $w$ of trace zero put
\[
 L(v,w)=S(v,v)-2A(v,w)-S(w,w).
\]
\begin{lem}\label{saddle}

With $v_0=(f+f^*)/2$ and $w_0=(f-f^*)/2$ we have
\[
 L(v_0,w)\le L(v_0,w_0)=B(f,f^*)\le L(v,w_0)
\]
for every $v,w$ with the specified traces.
\end{lem}
\begin{proof}
The $2$ weak equations give $S(v_0,\varphi)+A(w_0,\varphi)=0$ and $S(w_0,\varphi)+A(v_0,\varphi)=0$. Thus the linear terms in the variations vanish, leaving the squares with the stated signs. The middle equality follows by expansion.

\end{proof}

We can now understand how a finite calculation could bound the answer. Guessing $v$ gives an upper bound if we can control the maximum over $w$. Guessing $w$ gives a lower bound if we can control the minimum over $v$. We will do both by completing squares, with a vector field as an additional variable on each side.

We reduce the calculation to $3$ variables. Write the ordered eigenvalues of $zI_3+\sqrt{6/5}\,U(u)$ as
\[
 -d,\qquad x-d,\qquad x+y-d.
\]
Thus $x,y$ now denote gaps, $g=(2x+y)/3$ and $\partial_z=-\partial_d$. Conjugation by rotations preserves the forms and boundary data. By uniqueness $f,f^*$ are invariant, and we take invariant trials as well.

\begin{lem}\label{gaps}
Up to the same constant in all integrals, the volume element and the matrix of gradient scalar products in $(d,x,y)$ are
\[
 J\,dd\,dx\,dy,\qquad J=xy(x+y),\qquad
 M=\frac15\begin{pmatrix}9&6&0\\6&12&-6\\0&-6&12\end{pmatrix}.
\]
These formulas apply on the positive octant, with $d=0$ corresponding to the boundary of the cone.
\end{lem}
\begin{proof}
The $3$ infinitesimal rotations of a diagonal matrix give orthogonal directions of lengths proportional to the eigenvalue differences. The eigenvalue gradients have scalar products $1+(6/5)(\delta_{ij}-1/3)$ by projecting the diagonal matrix units onto the trace zero space. Taking differences gives $M$. The change from $z$ to $d$ at fixed gaps has absolute derivative $1$, so the denominator in our ratio becomes
\[
 I=\int_{x,y>0} J\beta^2\,dx\,dy=\frac{729}{4},
 \qquad \beta=e^{-x/3-y/6}.
\]

\end{proof}

In the next calculation all volume integrals are over the positive octant and $\nabla$ denotes the column of the $3$ partial derivatives. Write $div_J F=J^{-1}div(JF)$. For a scalar $v$ and a vector field $F$ define
\[
 Q(v,F)=\frac1I\int J\left(
 \nabla v^t M\nabla v+\frac34 v^2+F^t M^{-1}F
 +\frac43(\partial_d v+div_J F)^2\right).
\]
\begin{lem}\label{flux}

For another vector field $G$ with first component $G_1$ we have
\[
 1-\frac2I\int_{x,y>0}J\beta G_1(0,x,y)\,dx\,dy-Q(w,G)
 \ \le\ \frac C{C_K}\ \le\ 1+Q(v,F).
\]
Here $v$ has trace $\beta$ and $w$ has trace zero. We use finite sums of polynomials times decreasing exponentials, with $div_J F,div_J G$ square integrable for the weight $J$.

\end{lem}
\begin{proof}

For the upper bound write $-A(v,w_0)=\int J(\partial_d v)w_0$, dropping the common constant. The latter integral equals
\[
 \int J\left((\partial_d v+div_J F)w_0+F^t\nabla w_0\right).
\]
Complete the squares against $-S(w_0,w_0)$. For the lower bound write $-A(v_0,w)=-\int Jv_0\partial_d w$. Use
\[
 \nabla v_0^t M\nabla v_0\ge 2G^t\nabla v_0-G^t M^{-1}G
\]
and integrate the middle term by parts. The face $d=0$ gives precisely the displayed boundary term. The remaining scalar square is bounded by using
\[
 \tfrac34 v_0^2-2v_0(\partial_d w+div_J G)
 \ge -\tfrac43(\partial_d w+div_J G)^2 .
\]
For these integrations one can first use smooth invariant functions obtained by averaging smooth approximations over rotations. The faces of coincident eigenvalues give zero because $J$ vanishes there. Passage to the limit follows in the energy norm, using the extension above and approximating the zero trace remainders. The fluxes used below have square integrable weighted divergence.

\end{proof}

We now have all the ingredients to compute the limit. The following bounds use finite sums of exponentials and integer arithmetic.

\begin{thm}\label{factor}
For the limiting ratio of the probabilities of contraction in all $3$ directions, with and without the scan over masses, we have
\[
 2.7167224<\frac C{C_K}<2.7167248.
\]
In particular the ratio is strictly smaller than $e$.
\end{thm}
\begin{proof}
We give the trials and verify the arithmetic. For either vector field use the form
\[
 F=(P,xH+xyD,yH-xyD).
\]
Its advantage is that the denominators cancel. Indeed
\[
 div_J F=P_d+5H+xH_x+yH_y+2(y-x)D+xy(D_x-D_y).
\]
Expand the $4$ functions $v,P,H,D$ in exponentials $E_{abc}=e^{-ad-bx-cy}$ with positive rational $a,b,c$, and likewise for the lower bound. Products are evaluated by
\[
 \int J x^i y^j E_{abc}
 =\frac{(i+1)!(j+1)!}{a b^{i+2}c^{j+2}}
       \left(\frac{i+2}{b}+\frac{j+2}{c}\right).
\]
For the integral on $d=0$ simply omit $a$ in the denominator.

For a short check that the answer is smaller than $e$, take the $50$ triples in the product
\[
 \left\{\tfrac12,\tfrac34,1,2,4\right\}
 \times\left\{\tfrac13,\tfrac12,1,2,4\right\}
 \times\left\{\tfrac16,\tfrac13\right\}.
\]
Take all $50$ coefficients for each of $P,H,D$. For $v$ take the $40$ differences $E_{abc}-E_{1/2,b,c}$ with $a>1/2$, and add $E_{1/2,1/3,1/6}$ with coefficient $1$. Thus the minimum of $Q$ is the last pivot of a matrix of size $191$, putting this last function at the end. The matrix is positive definite by the squares in $Q$ and linear independence.

Here are details to reproduce the bound with integer arithmetic. Form the symmetric matrix of $Q$ in the indicated basis, taking the triples in lexicographic order, first the differences, then $P,H,D$ in turn and finally the fixed term. Multiply by $10^{30}$, round each entry down and add the dimension to the diagonal. For each successive pivot $p$, delete its row and column, replacing the remaining entries by
\[
 A_{ij}+\left\lfloor-\frac{A_{i1}A_{1j}}p\right\rfloor
          +n\delta_{ij}
\]
where $n$ is the remaining size and indices refer to the matrix before deletion, with the pivot first. At size $n$ the rounding error matrix has norm at most $n$. Thus each step gives an upper bound as quadratic forms, since eliminating a variable means minimizing over it. The last integer divided by $10^{30}$ lies between $1.71780467$ and $1.71780468$. This gives
\[
 \frac C{C_K}<2.71781<2.718<\sum_{j=0}^6\frac1{j!}<e.
\]
The complete calculation is in \texttt{small.py}.

For a finer calculation we let the $3$ rates vary over geometric progressions, rounded to multiples of $1/6000$. We include $1/3$ and $1/6$ in the last $2$ rate lists to represent the boundary value exactly. Large rates allow the trials to vary rapidly near a face. To impose the trace we again subtract exponentials having the same last $2$ rates. Both optimizations use the same matrix. Only the linear term changes.

The file \texttt{rates.txt} gives $2717$ rows of integers. Divide the first $3$ entries by $6000$ to get $(a,b,c)$, the next $4$ by $10^{10}$ to get the coefficients of $(v,P,H,D)$ and the last $4$ by $10^{10}$ for the corresponding lower trial. Summing scalar coefficients at fixed $b,c$ gives the required traces exactly. The script \texttt{bounds.py} uses the same moment formula, rounding each signed contribution from an unordered pair of rows, or from a boundary term, down to a multiple of $10^{-20}$. Adding one such unit per term gives the other endpoint. The resulting intervals, rounded outward, are
\[
 \begin{array}{|c|c|c|}\hline
 &\text{left endpoint}&\text{right endpoint}\\ \hline
 \text{lower trial}&2.7167224869376&2.7167224869377\\\hline
 \text{upper trial}&2.7167247636085&2.7167247636086\\\hline
 \end{array}
\]
which proves the stated bounds. The choice of coefficients by numerical minimization plays no role in the verification.
\end{proof}

Thus $C\simeq40.7882$. This answers the question about $e$, but leaves open whether the factor admits a simple closed form.

\subsection*{Computing the tails}

We give some numerical information, since the equivalent in Theorem 8.2 is rather slow to take effect. For $C$ one could simulate the process in Lemma 8.1 on a time grid. This misses some visits to $K$. Instead we can jump straight to the next supporting plane.

Start outside $K$, write $d=g(u)-z$ and choose $a$ as in the proof of Lemma~\ref{green}. Before entering $K$ we must hit $z'=a(u')$. The signed height starts at $-d$, with drift $-1$ and variance rate $9/5$. Hence we reach the plane with probability
\[
 e^{-10d/9}.
\]
Conditionally on reaching it, the time has the first passage law to $d$ for drift $+1$ and the same variance rate. Indeed the ratio of the path densities for the $2$ drifts up to the hit is the displayed constant, by completing the square at a bounded stopping time and then removing the bound. The components parallel to the plane are independent of this normal motion and retain their drift. We can therefore sample the point of contact and repeat with a new plane.

To integrate over the outside in Theorem 8.2 we use
\[
 e^{-z}e^{-10d/9}=e^{-g(u)}e^{-d/9}.
\]
So draw $u$ with density proportional to $e^{-g(u)}$ and independently draw $d$ exponential of mean $9$. After the first jump multiply the successive plane probabilities until the gap is small. If the resulting product is $W$, our estimate of $C/C_K$ is the sample mean of $1+9W$. Indeed the part inside $K$ gives $1$ and the first plane probability is already in the sampling law. To evaluate Lemma 8.1 retain the Gaussian factor at the original point in each of the $2$ integrals. Inside $K$ the conditional value of $z$ is $g(u)$ plus an independent exponential of mean $1$.

The small gap rule has a useful justification. If $0<d\le\eta$, the probability of subsequently hitting $K$ is at least $p(-\eta e_1)$ by addition in $K$. This tends to $1$ as $\eta\downarrow0$, since Brownian motion with drift enters the interior of $K$ immediately from the vertex, by scaling at small times and the zero-one law. On a path hitting $K$ in finite time the successive plane contacts cannot stay a positive distance from $K$, by continuity. Thus the rule converges as the tolerance decreases.

With $12$ million samples and gap $10^{-10}$ we found $C\simeq40.79$ and $C/C_K\simeq2.717$, with estimated sampling errors $0.014$ and $0.0009$, respectively. These errors are standard errors of the means. They do not measure numerical bias. The following ratios compare the probability with its leading term.
\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
$x$ & $2$ & $3$ & $5$ & $10$ & $20$\\
\hline
$F_c^{(3)}(m)/(C x^{-6}e^{-x^2/2})$ & $0.024$ & $0.085$ & $0.267$ & $0.633$ & $0.877$\\
\hline
\end{tabular}
\end{center}
Even at $x=10$ the ratio is only $0.63$. For moderate masses we recommend Lemma~8.1.

For an independent check use Lemma \ref{green}. In the coordinates of Lemma \ref{gaps}, with $x,y$ denoting eigenvalue gaps, we have
\[
 \Delta g=\Delta d=J^{-1}div(JM\nabla d)
 =\frac65\left(\frac1x+\frac1{x+y}\right).
\]
The formula holds in distributions by integration by parts since $J$ vanishes on the faces of coincident eigenvalues. The weight $e^{-g}\Delta g\,du$ therefore gives a gap density proportional to $y(2x+y)e^{-(2x+y)/3}$. Draw the gaps with this density and $d$ independently with exponential rate $1/s+1/9$. Absorbing the first plane probability as before gives
\[
 \frac C{C_K}=1+s+\frac{4/5}{1+s/9}E(W).
\]

Using $20$ million samples at each of the tolerances $10^{-10}$ and $10^{-12}$ gives $2.716677$ and $2.716735$. The combined estimate is $2.716706$ with estimated standard error $0.000046$. This agrees with the rational bounds.

\subsection*{How many small masses?}

The calculation at the other end concerns the exponent $\alpha$ in Theorem 8.3. We can first get an idea of its size from the $2$ angles in Proposition \ref{bothends}. The first eigenfunction on $D$ is invariant under conjugation by rotations, by positivity and simplicity. Thus the first eigenvalue is the infimum of
\[
 \frac{\displaystyle\int\left(f_t^2+\frac{f_\varphi^2}{\sin^2t}\right)
                 \sin^4t\,\sin(3\varphi)\,dt\,d\varphi}
      {\displaystyle\int f^2\sin^4t\,\sin(3\varphi)\,dt\,d\varphi},
 \qquad 0<t<T(\varphi)=\frac\pi2+\arctan\frac{2\cos\varphi}{\sqrt5},
\]
over invariant functions of finite energy vanishing at $t=T(\varphi)$. The angular measure was computed above, and the factor $1/\sin^2 t$ comes from the metric on the sphere of radius $\sin t$.

Using bilinear elements on a rectangular grid in $(t/T(\varphi),\varphi)$, with one common value at the pole, gives the following numerical values.
\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
Grid & $32\times16$ & $64\times32$ & $128\times64$ & $256\times128$\\
\hline
$\sqrt{4+\lambda_1}-2$ & $0.291889$ & $0.291510$ & $0.291408$ & $0.291381$\\
\hline
\end{tabular}
\end{center}
Replacing $T(\varphi)$ by either constant cap radius gives a check against the radial calculation. These estimates suggest $\alpha\simeq0.2914$. To certify an upper bound we need only one trial function with its integrals evaluated accurately. How can we obtain a lower bound as well?

We use the gap above the first eigenvalue and a second trial, this time a vector field. For related bounds by flux reconstruction see \v{S}ebestov\'a and Vejchodsk\'y \cite{SV}. We give the argument in a form which requires no second derivatives of the scalar trial.

\begin{lem}\label{residual}
Let $V\ne0$ belong to $H^1_0(D)$ and let $Y$ be a square integrable tangent field on $D$ with square integrable weak divergence. Write
\[
 m=\int_D V^2,\quad k=\int_D|\nabla V|^2,\quad
 E_1=\int_D|\nabla V-Y|^2,\quad E_2=\int_D|div\,Y+\tau V|^2.
\]
With all derivatives taken on the sphere, we have
\[
 \frac1m\left(k-\frac{2(E_1+E_2/5)}{(1-\tau/5)^2}\right)
 \le\lambda_1(D)\le\frac km
\]
for every $0<\tau<5$.
\end{lem}
\begin{proof}
The upper bound is immediate. The second Dirichlet eigenvalue is at least $5$, since extension by zero and the min-max principle compare it with the second eigenvalue of $S^5$, counting the constants first. In an orthonormal Dirichlet eigenbasis write $V=\sum v_j f_j$. For $\varphi$ perpendicular to $f_1$ we have
\[
 \left|\int_D(\nabla V\cdot\nabla\varphi-\tau V\varphi)\right|
 \le\left(\sqrt{E_1}+\sqrt{E_2/5}\right)\|\nabla\varphi\|_2
\]
by integrating the term in $Y$ by parts and using $5\|\varphi\|_2^2\le\|\nabla\varphi\|_2^2$. Taking $\varphi=\sum_{j\ge2}v_j f_j$ bounds its squared energy norm by $2(E_1+E_2/5)/(1-\tau/5)^2$. This suffices since
\[
 k-\lambda_1m=\sum_{j\ge2}(\lambda_j-\lambda_1)v_j^2\le\|\nabla\varphi\|_2^2 .
\]
\end{proof}

To avoid rounding trigonometric functions, we return to the eigenvalue gaps. A ray in the positive octant meets $d+x+y=1$ once. On that triangle use the unit square by writing
\[
 X=(d,x,y)^t=(rt,r(1-t),1-r)^t,\qquad h=X^tM^{-1}X .
\]
Here $r,t$ are new coordinates, and $h$ denotes the squared length of this representative in the original Euclidean metric. This follows from the gradient matrix $M$ in Lemma \ref{gaps}. The point on the unit sphere is represented by $X/\sqrt h$.

\begin{thm}\label{alpha}
The small mass exponent in $1-F_c^{(3)}(m)\sim C_0(c\sqrt m)^\alpha$ satisfies
\[
 0.291371320<\alpha<0.291371322 .
\]
In particular $\alpha=0.29137132$ to $8$ decimal places.
\end{thm}
\begin{proof}
Here are the formulas and the rational calculation. Write $L=1-r$, $U=1-t$, $B=1-rt$, $w=LU$, and put
\[
 N=\begin{pmatrix}L&L&-r\\ U&-t&0\end{pmatrix},
 \qquad A=NMN^t,\qquad q_V=(r V_r,V_t)^t.
\]
Suppressing the same positive factor throughout, the angular integrals are
\[
 m=\int\frac{r^2wB}{h^3}V^2,\qquad
 k=\int\frac{wB}{h^2}q_V^t A q_V ,
\]
where the integrals on the right use $dr\,dt$. Indeed, at scale $a$ the point $aX$ contributes the ordinary Jacobian $a^2 r$ and the eigenvalue factor $a^3 J(X)=a^3 r wB$. Substituting the Euclidean radius $a\sqrt h$ gives the weight in $m$. For a function constant along rays the derivatives of $r,t$ at $X$ are the rows of $N$, with the second divided by $r$. Passing to the unit sphere multiplies the gradient by $\sqrt h$. This gives $k$. Also $\det A=(108/25)h$ since the cross product of the rows is $-X$ and $\det M=108/25$.

Take $2$ more functions $P,Q$ on the square, put $b=(LP,UQ)^t$ and specify $Y$ by its flux, namely its coordinate components multiplied by the area density,
\[
 \mathcal F=\frac{wB}{h^2}(r^2 LP,r UQ)^t .
\]
Thus $\int_D Y\cdot\nabla f=\int\mathcal F^t(f_r,f_t)^t$ for invariant tests. The field is taken perpendicular to the rotation orbits. For general tests average over rotations first. Put $Z=Aq_V-rb$. Inverting the metric in the formula for $k$ gives
\[
 E_1=\int\frac{wB}{h^2}Z^t A^{-1}Z .
\]
For the other square differentiate the flux. With
\[
 \begin{split}
 W&=rLP_r+2(L-r)P+UQ_t-2Q,\\
 S&=B\big(\tau r V+hW-2(rLh_r P+Uh_t Q)\big)-hr(tLP+UQ)
 \end{split}
\]
we have $\partial_r\mathcal F_1+\partial_t\mathcal F_2+\tau r^2wB V/h^3=rw S/h^3$. Consequently
\[
 E_2=\int\frac{w}{B}\frac{S^2}{h^3}.
\]

We use $\tau=1.25038$ and polynomials of degree at most $5$ in each variable on $136$ rectangles. Divide each axis into $8$ equal parts and insert the $9$ extra points $2^{-j}/8$, $1\le j\le9$, on the $r$ axis. This refines the mesh near $d=x=0$, where the $2$ smallest eigenvalues vanish together. On each rectangle \texttt{angular.txt} gives the values of $V,P,Q$ on the equally spaced $6\times6$ grid including its boundary, multiplied by $10^{10}$. These determine the polynomials by interpolation.

The checker verifies that $V$ is continuous, zero on $t=0$ and on $r=0$, and that $P$ agrees across lines of constant $r$ and $Q$ across lines of constant $t$. On the first strip $V$ is divisible by $r$, so $V_t/r$ stays bounded. Thus $V$ is Lipschitz in the normalized ordered eigenvalues and lifts to $H^1_0(D)$. The normal fluxes agree across cell edges. At $r=1$ and $t=1$ the corresponding normal components vanish, as they do at $r=0$. Hence integration by parts on the rectangles against smooth invariant tests gives the weak divergence used above. The displayed integrals are finite, since $h$ is bounded below and $w/B\le1$.

For clarity we describe the error control. Replace $w/B$ in $E_2$ by its maximum on each rectangle, attained at the corner with smallest $r,t$. All $4$ integrands are now polynomials divided by $h^3$, with numerators at least zero. On each cell let $a,b$ be the smallest and largest coefficients of $h$ in the Bernstein basis of degree $2$ in each variable. These bound $h$ by positivity and partition of unity, and the checker verifies $a>0$. Put $H=(a+b)/2$, $\eta=(b-a)/(b+a)$. In
\[
 h^{-3}=H^{-3}\sum_{j\ge0}\binom{j+2}{2}(1-h/H)^j
\]
the relative error after $n$ terms is at most
\[
 (1+\eta)^3\binom{n+2}{2}\frac{\eta^n}{(1-\eta)^3}.
\]
Indeed $\binom{n+j+2}{2}\le\binom{n+2}{2}\binom{j+2}{2}$. Stop when this bound is at most $10^{-12}$, which takes at most $41$ terms. Integrate the resulting polynomials exactly and divide by $1\pm10^{-12}$ to enclose each integral. Rounding the endpoints outward to multiples of $10^{-20}$ before summation, the script \texttt{exponent.py} gives
\[
 \begin{split}
 1<m<1.00000000001,\qquad &1.25038253330<k<1.25038253332,\\
 E_1<1.5171\cdot10^{-9},\qquad &E_2<8.710\cdot10^{-10}.
 \end{split}
\]
The bounds follow from Lemma \ref{residual} and $\lambda_1=\alpha(\alpha+4)$.
\end{proof}

The $2$ ends of the mass law thus involve different features of the same cone. Its exterior hitting probability gives the large mass factor, and its exterior angular eigenvalue gives the small mass exponent.

\section{Can these masses belong to groups?}

Suppose we try to turn the first crossing calculation into a list of objects. If a particle belongs to an object of mass $m$, every other particle in the same object must also be assigned $m$. In this section we quantify how often one can meet this requirement even approximately. The groups may be chosen after seeing all the trajectories.

For fixed $c>0$ denote the limiting volume mass at $q$ by $Y_c(q)=1/\tau_c(q)$. The dependence on the center now matters. In particular the Brownian motions at distinct centers come from the same spatial white noise.

It will be convenient to run the noise in the opposite direction. Write
\[
 Z_q(y)=yB_{1/y}(q)=\sqrt\rho\,W({\bf1}_{B(q,y^{1/3})}),\qquad y>0 .
\]
This is Brownian motion in the mass $y$, starting at zero. The mass $Y_c(q)$ is the last $y$ with $Z_q(y)\ge cy$, so $Z_q(Y_c(q))=cY_c(q)$ almost surely. We first estimate how nearly $2$ particles can agree. Throughout this section fix $c>0$, $0<m<M<\infty$ and $0<D<\infty$. Constants can depend on these parameters.

\begin{lem}
For $0<\delta<m/12$ and $0<|v|\le D$ we have
\[
 P\big(m-2\delta\le Y_c(0)\le M+2\delta,\
 |Y_c(0)-Y_c(v)|\le3\delta\big)\le C\frac{\sqrt\delta}{|v|}.
\]
In particular the $2$ masses almost surely differ for distinct centers.
\end{lem}
\begin{proof}
Put $b=|v|$. Condition on the white noise on the subspace of radial functions about $0$. This fixes $x=Y_c(0)$. Write $Z_v=X+U$ by projecting the noise kernels onto this subspace and its orthogonal complement. Thus $X$ is known and $U$ is independent of the conditioning.

The radial part is smoother than Brownian motion. On $J=[m/2,2M]$ it has an absolutely continuous version with
\[
 E\left(\int_J|X'(y)|^2\,dy\right)\le C/b .
\]
Indeed for $R=y^{1/3}$ the radial projection of the ball indicator at radius $r>0$ is the spherical cap fraction
\[
 \frac12\left(1-\frac{r^2+b^2-R^2}{2rb}\right)
\]
clipped to $[0,1]$. Its derivative in $y$ is $1/(6rbR)$ for $|R-b|<r<R+b$ and zero elsewhere, almost everywhere. Squaring and integrating against $4\pi\rho r^2\,dr$ gives the bound $C/b$ since the interval has length at most $2b$. Integrate the derivative in $y$ and apply the white noise isometry to obtain the asserted version.

On the specified range of $x$ put $I=[x-3\delta,x+3\delta]\subset J$. We have
\[
 E\left({\bf1}_{\{m-2\delta\le x\le M+2\delta\}}
 \sup_{y\in I}|Z_v(y)-Z_v(x)|\right)\le C\sqrt{\delta/b}.
\]
For $X$ use Cauchy-Schwarz on $I$ and the derivative estimate. For $U$ the center $x$ can be held fixed by independence. For each fixed $x$, the expected supremum of its increments is bounded by the corresponding Brownian expectation by conditioning $Z_v$ on the orthogonal complement and using Jensen's inequality. This costs $C\sqrt\delta$ by Brownian scaling.

We now find a single Gaussian variable which translates the whole path on $I$. Put
\[
 A=B(v,(x-3\delta)^{1/3})-B(-v,(x+3\delta)^{1/3}).
\]
We have $\rho |A|\ge k b-6\delta$ for some $k>0$. Indeed at equal radii $R=x^{1/3}$ the difference of the balls has mass $R^3$ for $b\ge R$ and $3R^2 b/2-b^3/2$ otherwise, by integrating the circular sections. Changing the $2$ masses costs at most $6\delta$. If $kb<12\delta$ the claimed probability bound is trivial after enlarging $C$.

Otherwise take the unit vector $f=({\bf1}_A-{\bf1}_{-A})/\sqrt{2|A|}$. It is odd and hence orthogonal to the radial subspace. Given the radial noise it is fixed. Each ball centered at $v$ for $y\in I$ contains $A$ and misses $-A$ up to null sets. Thus the contribution of $W(f)$ to $Z_v(y)$ is the same Gaussian of variance $\rho|A|/2\ge kb/4$ throughout $I$. Condition further on the remaining orthogonal noise. For $Z_v(y)=cy$ to occur on $I$ this Gaussian must fall in an interval of length at most
\[
 2\sup_{y\in I}|Z_v(y)-Z_v(x)|+6c\delta .
\]
The increments are already fixed by the conditioning. Multiply by the density bound $C/\sqrt b$ and average. This proves the estimate. Letting $\delta$ decrease to zero and exhausting the positive mass axis gives the last assertion.
\end{proof}

For the spatial average we shall use the fact that the last crossing can be read from a bounded neighborhood except on an event of small probability.

\begin{lem}
Write $Y_i=Y_c(q_i)$. For any measurable $H$ with $0\le H\le1$ the quantity
\[
 Q_h=\frac1{A_h}\sum_i m_i\sum_{|q_i-q_j|\le D}m_j H(Y_i,Y_j)
\]
satisfies $Q_h-E(Q_h)\to0$ in probability. The same holds for a single sum $A_h^{-1}\sum_{i\in I_h}m_i H(Y_i,Y_i)$ on any deterministic set of labels $I_h$.
\end{lem}
\begin{proof}
Restrict the last crossing at each label to masses at most $K^3$. This changes the answer there with probability at most $F_c(K^3)$. Since each inner mass sum is bounded by $C(D+h)^3$, the expected absolute change in $Q_h$ is at most $C F_c(K^3)$. The truncated inner sums use only the noise within $K+D$ of their centers. At distances greater than $2(K+D)$ they are independent. The variance of the resulting average is $O_K(1/A_h)$ as in Section 7. Let $h$ tend to zero and then $K$ to infinity. The single sum works in exactly the same way.
\end{proof}

We can now allow a fixed tolerance. A positive fraction can then agree, but this fraction has an upper bound which goes to zero with the tolerance.

\begin{thm}
Let $\mathcal G$ run over families of disjoint particle groups $G$ of label diameter at most $D$, with $m\le m(G)=\sum_{i\in G}m_i\le M$. Put
\[
 p_h(\delta)=\max_{\mathcal G}\frac1{A_h}\sum_{G\in\mathcal G}\sum_{i\in G}
    m_i{\bf1}_{\{|M_h(q_i,c)-m(G)|\le\delta\}} .
\]
For each fixed $0<\delta<m/12$ we have $p_h(\delta)\le C\delta^{1/4}+o_P(1)$, with $C$ independent of $\delta$. If $m<a<M$ and $2a^{1/3}<D$ we also have
\[
 p_h(\delta)\ge\frac{\pi}{6}\big(F_c(a-\delta)-F_c(a+\delta)\big)-o_P(1)
\]
for each such $\delta$. In particular $p_h(\delta_h)\to0$ in probability whenever $\delta_h\downarrow0$.
\end{thm}
\begin{proof}
For each fixed $\eta>0$ the mass fraction with $|M_h(q_i,c)-Y_i|>\eta$ tends to zero in probability. Indeed the indicator comparison of Section 7 gives this at each fixed threshold, and the finite grid and tail argument of Theorem \ref{pairmass} gives the assertion for the masses. The same reasoning applies to the masses from close pairs.

Discard this exceptional fraction at $\eta=\delta/2$. In any family let $a_G$ be the mass of remaining matches in $G$ and $p=A_h^{-1}\sum_G a_G$. There are at most $A_h/m$ groups. By Cauchy-Schwarz
\[
 mp^2\le\frac1{A_h}\sum_G a_G^2\le Q_h
\]
with $H(x,y)={\bf1}_{\{m-2\delta\le x\le M+2\delta,\ |x-y|\le3\delta\}}$, since every ordered pair of remaining matches in one group passes these tests. The diagonal costs $O(h^3)$. For the other pairs the first lemma gives
\[
 E(Q_h)\le Ch^3+C\sqrt\delta\,
 \sup_i\sum_{0<|q_i-q_j|\le D}\frac{m_j}{|q_i-q_j|}
 \le Ch^3+C'\sqrt\delta
\]
by summing over dyadic shells. The second lemma now proves the upper bound simultaneously for all families.

For the lower bound pack open balls of radius $a^{1/3}$ on a cubic grid of spacing $2a^{1/3}$, keeping those contained in the bulk. They cover an asymptotic fraction $\pi/6$ of the mass by the ratio of ball to cube volume. The boundary cubes have negligible total mass fraction, and each ball has particle mass $a+O(h)$. Take its particles as one group. For fixed $0<\eta<\delta/2$, count the covered labels with $|Y_i-a|\le\delta-2\eta$, discarding the exceptional fraction at tolerance $\eta$. These labels match for all small $h$. Apply the single sum assertion and let $\eta\downarrow0$. Finally use monotonicity and the upper bound at arbitrarily small fixed $\delta$ to obtain the vanishing tolerance result.
\end{proof}

This proves Theorem C. Both bounds also apply to the masses obtained by counting close pairs, by the same exceptional fraction argument.

In connection with this question, Sheth and Lemson \cite{SL} construct random partitions for merger histories with white noise initial conditions. White \cite[Fig.~8]{White}, following Cole \cite{Cole} and Bond et al. \cite{BCEK}, compares the predicted and simulated group masses for individual particles. A recent comparison by Wis{\l}ocka et al. \cite{Wis} also shows substantial scatter. Our estimate concerns the best local grouping of the very same realization in the regime of this paper. It leaves open equality of the $2$ mass distributions.

One might try to select the objects by asking whether they are gravitationally bound in isolation. There is a simple difficulty with this proposal near the common turnaround.

\begin{prop}
At $t_h(c)$ fix $m>0$ and $0<D<\infty$. With probability tending to one, every subset $G$ of bulk particles of mass at least $m$ and label diameter at most $D$ has negative internal energy. More precisely, the ratio of its internal kinetic energy to the absolute value of its internal potential energy tends to zero uniformly over these subsets.
\end{prop}
\begin{proof}
Write $b_G=\sum_{i\in G}m_i$. In the bulk $a'(t_h(c))=O(\varepsilon)$, so Section 4 gives $\max_i|x'_i(t_h(c))|\le C\varepsilon L^p$ there, using $|q_i|\le L^2$. The kinetic energy in the frame of the center of mass is at most $C b_G\varepsilon^2 L^{2p}$. The physical diameter is at most $C D$ by Section 5. Thus the absolute value of the potential energy is at least
\[
 \frac{b_G^2-\sum_{i\in G}m_i^2}{2CD}
 \ge \frac{b_G(b_G-\rho h^3)}{2CD}.
\]
Division proves the claim uniformly for $b_G\ge m$.
\end{proof}

This test accepts overlapping sets just as readily as disjoint ones. A small kinetic energy per unit mass at a single time is common to the entire core. The tide from the rest of the cloud, illustrated in Section 1, is absent from the internal energy calculation.

What remains of the original mechanical question? At the time investigated here the cloud is still close to a homogeneous expansion by a factor of $2$. Its velocities distinguish regions which have turned around, while its density contrast on the tested scales still vanishes. The comparison with a uniformly invertible motion ceases to be useful near a collapse. After trajectories cross in position space, the velocity at a given location can have several values. We can still count pairs of marked particles, although the proof comparing their count with volume no longer applies.

A next question is to find disjoint sets of particles which stay together for many internal dynamical times, allowing for the external tidal field and the escape of particles. Even a lower bound on the mass fraction in such sets would address a different stage of the dynamics. A stability theorem for a hierarchy already in place would still leave the probability of reaching that hierarchy to be determined. The results here concern the beginning of contraction, leaving this question of formation and survival open.

\section{Ejecta around a moving remnant}

We now remove the center of the ball. There are $2$ reasons to do this carefully. The center has to attract the ejecta, and the ejecta in turn have to accelerate the center. Also, a point mass placed arbitrarily in a uniform ball will generally destroy the common turnaround time on which the calculation relies.

Here is a way of preserving it. Replace the matter removed from the ball by a single mass. By Newton's shell theorem, an outside observer measuring the unperturbed gravitational field will be unable to tell the difference. We shall check this argument for the actual particles, whose positions and velocities need have no spherical symmetry.

\begin{defn}
Use the parameters $h,L,l,\varepsilon,\rho_L,f$ of Section $2$. Fix $0<\beta<1$, put $R_*=\beta L^2$ and set
\[
 d_L(q)=\rho_L(q)\left(1-f\left(\frac{|q|-R_*}{L}\right)\right),
 \qquad M_*=\int_{\mathbb R^3}(\rho_L-d_L)\,dq .
\]
The ejecta have labels $q_i\in h\mathbb Z^3$ of positive mass $m_i=h^3d_L(q_i)$. A further particle of mass $M_*$ has initial position and velocity zero. All these particles evolve under their mutual Newtonian attraction.
\end{defn}

Thus, writing $x_*$ for the remnant, the ejecta equation acquires the term $M_*K(x_*-x_i)$ and the remnant satisfies
\[
 x_*''=\sum_i m_i K(x_i-x_*),\qquad K(z)=\frac{z}{|z|^3}.
\]
The initial data of the ejecta are those of Section 2 with the cutoff potential $\psi$ replaced by
\[
 \psi_*(q)=\left(1-f\left(\frac{|q|-R_*-2L}{L}\right)\right)\psi(q).
\]
In this section and the next, the bulk consists of the labels with
\[
 R_*+4L\le |q_i|\le L^2-3L .
\]
All mass fractions refer to the ejecta alone and use $A_h=\sum_i m_i$. The remnant is excluded from the groups in Section 9. We have
\[
 M_*=\beta^3 L^6+O(L^5),\qquad A_h=(1-\beta^3)L^6+O(L^5).
\]
Indeed both transition layers have volume $O(L^5)$ and the lattice cubes meeting their boundaries give a smaller error. The bulk again carries a fraction tending to one of the ejecta.

\begin{thm}
For the experiment just defined, the collision-free trajectory estimate of Section $4$ holds with the comparison motion below, including the remnant. The strain estimate of Section $5$, the close pair and volume results of Section $7$, the directional law of Section $8$ and the disjoint group obstruction of Section $9$ hold for the ejecta, with the same constants in the limiting distributions.
\end{thm}
\begin{proof}
For $r\ge R_*$ put
\[
 k_*(r)=\frac{M_*+4\pi\int_0^r s^2d_L(s)\,ds}{r^3}.
\]
This is exactly $1$ on $[R_*+L,L^2]$, and agrees with $k$ of Section 3 on the whole interval $[R_*+L,\infty)$. On the inner transition we have
\[
 1\le k_*(r)\le (1+L/R_*)^3,\qquad
 rk_*'(r)=4\pi d_L(r)-3k_*(r)\le0 .
\]
The lower bound follows because the entire missing mass has already been placed at the center, including the portion removed at radii greater than $r$.

For interpolation and quadrature extend $k_*$ smoothly through the empty cavity. On $0<r<R_*$ prescribe
\[
 k_*'(r)=-3M_*r^{-4}\left(1-f\left(\frac{r-R_*+L}{L}\right)\right)
\]
and match the value at $R_*$. This works since $d_L$ vanishes to all orders there. The extension is constant near zero. We have $0\le k_*\le1+O(1/L)$ and $-C\le rk_*'\le0$. Smooth dependence in Section 1 allows these slightly larger parameters on the same compact time interval for large $L$. The comparison $A_k\le0$ continues to hold.

For the ejecta and the remnant use respectively
\[
 X(t,q)=A(t,k_*(|q|))q-\varepsilon b(t)\nabla\psi_*(q),
 \qquad X_*(t)=0 .
\]
The radial derivative bounds of Section 3 apply on all of space, with constants allowed to depend on $\beta$. The smooth extension in the empty region is only used to estimate derivatives. The unperturbed equations need to hold on the ejecta and at the point, where they follow from spherical symmetry.

The displacement is supported in the uniform annulus. On this support the density in physical coordinates is $\rho/a^3$ and the background field is $-x/a^3$, including the point contribution. The first variation at a fixed position is again $3w/a^3$ by the compact gradient calculation of Section 3. In particular it vanishes at the origin. Moving the observation point contributes $-w/a^3$ on the support. All terms involving the central mass have a regular Taylor remainder since the ejecta stay at distance at least a constant times $R_*$ from the comparison center and $M_*/R_*^3$ is bounded. The continuum residual is thus $O(\varepsilon^2 L^p)$, also at the remnant.

For the quadrature of the ejecta force the subtraction in Section 4 works with the smooth density $d_L$. At the origin the integrand vanishes nearby. The point force in the ejecta equation is evaluated exactly. In the stability estimate, include the remnant error in the maximum $e(t)$. The extra force differences are bounded by
\[
 C e(t)\frac{M_*+A_h}{R_*^3}\le C_\beta e(t).
\]
Thus the same second order comparison proves the error $h^{3/2-o(1)}$ for positions, velocities and accelerations. In particular this bounds the actual recoil of the remnant over the interval.

Each test ball and the tetrahedra meeting it lie in the uniform annulus. The injectivity argument applies on each convex ball, and $\psi_*=\psi_l$ there. This gives the strain estimate.

For the weighted count, the labels in each tested ball form a full piece of the same lattice as in Section 7. Both the position and the velocity differences used in Theorem \ref{close} have the estimates proved there. The remnant never enters the sum over red particles. Thus the comparison of the $2$ times is uniform in the annulus, including for the balls nearest its $2$ bulk boundaries.

The one-center noise calculation is unchanged. For averaging and the pair estimate one only needs $A_h\to\infty$, negligible excluded mass and the local bound $\sum_{|q_i-q|\le D}m_i\le C(D+h)^3$, all of which hold. The packing in Section 9 loses a vanishing fraction of the available mass in cubes meeting either edge of the annulus. This proves the theorem.
\end{proof}

This proves Theorem E from the introduction. Multiplying the weight there by its normalizing constant and the count by the time-independent factor of Section 7 leaves the minimum unchanged. The two-snapshot version applies to the ejecta as well.

The matching of the mass is an assumption on the initial profile. If we keep the same layer and change the central mass by $\Delta M$, then $k_*(r)$ on the uniform annulus becomes $1+\Delta M/r^3$. For a change comparable to $L^6$ this varies by order one across the layer. The synchronized background used here would then be lost.

To read the limit in physical units, fix an initial outer scale $R_0$ and total mass scale $M_0$. Multiply lengths, masses and times by
\[
 \frac{R_0}{L^2},\qquad \frac{M_0}{L^6},\qquad
 \sqrt{\frac{R_0^3}{G M_0}},
\]
respectively. The remnant mass tends to $\beta^3M_0$. A fixed test mass $m$ represents $mM_0/L^6$ in these units. It contains increasingly many particles while its fraction of the ejecta tends to zero. This distinction is essential in interpreting the mass law.

\subsection*{What if the remnant has the wrong mass?}

There is a surprise here. Adding a little mass at the center changes the time at which a particle starts coming back. To first order it makes no change at all to the time at which a small ball of matter begins to shrink. The extra radial attraction stretches the ball in one direction and squeezes it in the other $2$. Here is a calculation of the first term which survives.

Write $P(t)=\partial_k A(t,1)$ and introduce the function $w$ by
\[
 w''=\frac{2w}{a^3}+2a\left(\left(\frac Pa\right)'\right)^2,\qquad
 w(0)=w'(0)=0,\qquad d_0=\frac{3w'(T)}{b'(T)} .
\]
We have $P''=2P/a^3-1/a^2$ with zero initial data. Thus $P'(t)<0$ and $w'(t)>0$ for $0<t\le T_1$, by integration, so $d_0>0$.

\begin{thm}\label{offcenter}
For any fixed $0\le\theta\le1$ keep the initial ejecta, $\varepsilon=h^{3/4}$ and $t_h(c)$ of the matched experiment, but give the remnant mass $M_*+\xi L^6\sqrt{\varepsilon}$ with fixed $\xi\in\mathbb R$. For fixed $c,m>0$ the ejecta mass fraction passing the volume test above mass $m$ converges in probability to
\[
 \frac3{1-\beta^3}\int_\beta^1 u^2\,2\overline\Phi
 \left(\left[c-d_0\xi^2 u^{-6}\right]_+\sqrt m\right)\,du .
\]
For $\xi\ne0$, with probability tending to $1$, no bulk ball passes the directional test at this time. All bulk particles are moving inward if $\xi>0$ and outward if $\xi<0$.
\end{thm}
\begin{proof}
At initial radius $r$ in the uniform annulus put $u=r/L^2$ and $\delta=\xi\sqrt{\varepsilon}\,u^{-3}$. The radial background is $q\to A(t,1+\delta)q$. Its 2 tangential stretches and its radial stretch are respectively
\[
 A,\quad A,\quad B=A-3\delta A_k .
\]
The last formula follows from $r\delta'=-3\delta$ with the derivative here taken in $r$. In particular the linear term in $A^2B$ vanishes. Put $j=(A^2B)^{1/3}$ and $v=A'/A$, $v_r=B'/B$, with time derivatives again. Differentiating $A''=-(1+\delta)/A^2$ in $k$ gives
\[
 2A''/A+B''/B=-3/(A^2B),\qquad
 j''=-1/j^2-\tfrac29 j(v_r-v)^2 .
\]
Indeed $j'/j=(2v+v_r)/3$, and the square term is the variance of the $3$ rates. Since $v_r-v=-3\delta(P/a)'+O(\delta^2)$ and $j(0)=j'(0)=1$, Taylor expansion of this equation gives
\[
 j=a-\delta^2 w+O(|\delta|^3)
\]
uniformly with $2$ time derivatives. This explains the square and its sign.

We give the error estimates for using this background in the particle system. On the whole ejecta support add $\xi L^6\sqrt{\varepsilon}/r^3$ to $k_*(r)$. Extend the addition smoothly by cutting it off below $R_*$, making it zero below $R_*/2$. Its size and its first derivative multiplied by $r$ are $O_\beta(\sqrt{\varepsilon})$. The radial map therefore retains the uniform derivative and separation bounds. The unperturbed shell equations still hold exactly, since the ordering of the shells is preserved.

Keep the displacement $-\varepsilon b\nabla\psi_*$. Its linear force response changes by $O(\varepsilon^{3/2}L^p)$. Indeed for a pair of labels at distance $s$, the background difference changes by $O(\sqrt{\varepsilon}\,s)$, whereas the displacement difference is $O(\varepsilon L^p s)$. The bound $|D^2K|\le C/s^4$ along the interpolation gives $O(\varepsilon^{3/2}L^p/s^2)$, integrable with a polynomial cost in $L$. The change of the central mass in the linear response satisfies the same integrated bound since $r\ge R_*$. This argument includes the response at the origin. The quadratic remainder and quadrature bounds are unchanged. Consequently the argument of Section 4 gives a trajectory error with $2$ time derivatives bounded by
\[
 (h^2+\varepsilon^{3/2})h^{-o(1)}=h^{9/8-o(1)}=o(h).
\]

For clarity we record why this error is sufficient for the averaged strain. Write $F_0$ for the background gradient and $E$ for the interpolation error including the trajectory error. We have $\|E\|_\infty\le h^{9/8-o(1)}$ and $\|DE\|_\infty\le h^{1/8-o(1)}$, also after $2$ time derivatives. In the integrals of $\det F$ and $F'(\mathop{\rm cof} F)^t$ we can remove $DE$ at cost $O(L\|E\|_{C^2_t C^0_q})$ after averaging, including one time derivative. Indeed each entry is a sum of determinants of $3$ gradient rows. Expand by multilinearity. If a row is the gradient of an error component, integrate it by parts. The cross product of the other $2$ gradients is divergence free on each tetrahedron and its normal component agrees across faces, since it uses only tangential derivatives. Only the outer sphere remains, with area to volume ratio $3/R$. All gradient factors are bounded. This argument also applies to the time derivatives of the rows.

We can now use the smooth deformation in the strain. Replacing the radial background by $aI_3$ in the terms linear in the random displacement costs $O(\varepsilon^{3/2}L^p)$. The background trace is $3j'/j$. Across a tested ball $u$ varies by at most $1/L$, so its term of order $\delta^2$ varies by $O(\varepsilon/L)$. Thus, with $u$ evaluated at the center,
\[
 \frac{a(T)}{\varepsilon b'(T)}Tr(S_h(t_h(c),q,R))
 =c-d_0\xi^2u^{-6}-\langle\Delta\psi_l\rangle_{B(q,R)}+o(1)
\]
uniformly. The strict decrease and endpoint signs persist by the same derivative estimates. The threshold comparison of Section 7 applies uniformly to the bounded range of thresholds since the Brownian maximum has a continuous distribution, including at zero. For thresholds at or below zero the limiting probability is $1$. Spatial averaging works with the deterministic threshold at each center, and the radial Riemann sum gives the formula.

Finally, at this time the leading tangential and radial rates are $\delta P'(T)/a(T)$ and $-2\delta P'(T)/a(T)$, respectively, up to $o(\sqrt{\varepsilon})$. The directions vary by $O_\beta(1/L)$ across a ball. For $\xi\ne0$ at least one rate is uniformly positive on the scale $\sqrt{\varepsilon}$, even after averaging. The velocity relative to the remnant projected on the radial direction, divided by $r$, is $\delta P'(T)+o(\sqrt{\varepsilon})$. This proves both sign assertions.
\end{proof}

We can even evaluate the shift. For $k$ near $1$ the maximum of $A(t,k)$ is attained at
\[
 T(k)=\frac{k}{(2k-1)^{3/2}}(\pi-u_0+\sin u_0),
 \qquad \cos u_0=1/k-1 .
\]
Indeed the energy integral of Section 1 gives $A=k(1-\cos u)/(2k-1)$ and $dt/du=A/\sqrt{2k-1}$. Thus $T'(1)=-2T-1$ and $T''(1)=9T+5$. Expanding in time about the maximum, where $A'''=0$, gives
\[
 A'(T,k)=\frac{(2k-1)^2}{4k}(T(k)-T)+O(|k-1|^3).
\]
Also $j^3=A^3-\delta\,\partial_k(A^3)$, so $w=A_{kk}(t,1)/2+P^2/a$. At $T$ we have $P=-2$, $P'=-(2T+1)/4$ and $A_{kk}'=-(3T+1)/4$. Consequently
\[
 w'(T)=\frac{5T+3}{8},\qquad
 d_0=\frac{3(5T+3)}{2(3(1+\theta)T+2+\theta)}.
\]
Thus $d_0$ decreases with $\theta$. It is about $2.44852$ when only the velocities are random and $(5T+3)/(4T+2)\simeq1.29071$ for our usual choice $\theta=1$. The dependence enters entirely through the time scale $b'(T)$.

For example, if $d_0\xi^2<c<d_0\xi^2/\beta^6$, there is an inner region where every fixed mass threshold is exceeded in the limit, and an outer region with a strictly positive effective barrier.

Where the effective threshold vanishes the calculation gives no finite limiting mass. In the rest of the paper we return to the matched remnant.

\section{Shrinking while flying outward}

Return to the question about the knot of debris. To an observer at the remnant, a particle in the knot has distance $R_i(t)=|x_i(t)-x_*(t)|$. To a neighbor in the same knot its motion relative to the other particles is what matters. The first measurement involves a velocity, the second a velocity difference. In our experiment they involve different derivatives of one Gaussian field.

For a bulk label let $r_i=|q_i|$, $u_i=r_i/L^2$, $\omega_i=q_i/r_i$. With $\Gamma_1=\Gamma*\eta$ as in Section 2 put
\[
 \kappa^2=\rho^{-1}\|\partial_1\Gamma_1\|_2^2,\qquad
 Z_i=\frac{\omega_i\cdot\nabla\psi_l(q_i)}{\kappa\sqrt L}.
\]
Radial symmetry and the scaling in Section 3 make each $Z_i$ a standard normal variable. The variables at different labels can be correlated.

\begin{lem}
With probability tending to $1$, every bulk distance $R_i$ has a unique maximum on $[0,T_1]$, attained in its interior. Uniformly on this interval and over the bulk,
\[
 R_i'=a'r_i-\varepsilon b'\kappa\sqrt L\,Z_i+o(\varepsilon\sqrt L),
 \qquad R_i''=a''r_i+o(L^2).
\]
In particular, at each fixed $c>0$ all bulk particles are still receding from the remnant at $t_h(c)$ with probability tending to $1$.
\end{lem}
\begin{proof}
A union bound on the Gaussian coordinates gives $\max_i|\nabla\psi_l(q_i)|\le C L$ in the bulk with probability tending to one. Indeed each coordinate has variance $\kappa^2 L$ and there are $O(L^6 e^{3L})$ labels, so a sufficiently large constant $C$ works.

Write $y_i=x_i-x_*$ and $e_i=y_i/R_i$. The trajectory estimate gives
\[
 y_i=a q_i-\varepsilon b\nabla\psi_l(q_i)+O(h^{3/2-o(1)})
\]
with the same accuracy for $2$ time derivatives. Since $r_i\ge\beta L^2$, we have $|e_i-\omega_i|=O(\varepsilon/L)$. In $R_i'=e_i\cdot y_i'$ the error from changing the unit vector in the background term is quadratic in this angle, by $1-e_i\cdot\omega_i=|e_i-\omega_i|^2/2$. In the perturbation it is $O(\varepsilon^2)$. This proves the first formula. For the second use
\[
 R_i''=e_i\cdot y_i''+
       \frac{|(I_3-e_i e_i^t)y_i'|^2}{R_i}.
\]
The transverse velocity is $O(\varepsilon L)$. Thus $R_i''<0$ throughout, and the initial and final radial velocities have opposite signs. At $t_h(c)$, $a'=\varepsilon c b'(T)/3+O(\varepsilon^2)$. The outward term has size at least a constant times $\varepsilon L^2$, while the perturbation is $O(\varepsilon L)$.
\end{proof}

We can now read the $2$ measurements side by side. For $c,m>0$, sample a label by mass. The probability that some ball centered there of mass at least $m$ has ceased to expand tends to $2\overline\Phi(c\sqrt m)$. With high probability every particle in the bulk is still going outward. For example $c\sqrt m=1$ gives about $31.7$ percent. The balls can overlap.

When do the particles themselves start coming back? Set
\[
 t_h^{\,r}(z)=T-\frac{\varepsilon b'(T)\kappa}{|a''(T)|L^{3/2}}z,\qquad
 Q_\beta(z)=\frac{3}{1-\beta^3}\int_\beta^1 u^2\overline\Phi(zu)\,du .
\]
For each fixed $z$ and $c>0$ this time is later than $t_h(c)$ for all sufficiently small $h$. Write $\tau_i^r$ for the time of maximum distance, using $+\infty$ in case of failure.

\begin{thm}
In the ejecta model of Section $10$, for fixed $z\in\mathbb R$ the mass fraction of bulk particles having passed radial turnaround by $t_h^{\,r}(z)$, measured against all the ejecta, converges in probability to $Q_\beta(z)$. For every $c,m>0$ we have also
\[
 \frac1{A_h}\sum_{i\ {\rm bulk}}m_i
 {\bf 1}_{\{M_h(q_i,c)\ge m\}}{\bf 1}_{\{\tau_i^r\le t_h^{\,r}(z)\}}
 \ \longrightarrow\ 2\overline\Phi(c\sqrt m)\,Q_\beta(z)
\]
in probability. Thus the $2$ limiting measurements are independent at a particle sampled by ejecta mass.
\end{thm}
\begin{proof}
Taylor expansion in the lemma gives, uniformly in the bulk,
\[
 \frac{R_i'(t_h^{\,r}(z))}{\varepsilon b'(T)\kappa\sqrt L}
       =zu_i-Z_i+o(1)
\]
with probability tending to one. By strict concavity and the bounded normal density we can therefore replace the radial indicator by $I_i={\bf 1}_{\{Z_i\ge zu_i\}}$, with mean absolute error tending to zero uniformly in $i$. Likewise Section 7 replaces the volume indicator by $J(q_i)={\bf 1}_{\{\max_{s\le1/m}B_s(q_i)\ge c\}}$. For the radial fraction alone take $J=1$.

At one label the kernel defining $Z_i$ is odd about $q_i$, whereas all the ball indicators defining $B_s(q_i)$ are even there. The scalar products vanish. Joint Gaussianity and continuity therefore give independence from the whole path, and
\[
 E(I_iJ(q_i))=\overline\Phi(zu_i)E(J(q_i)).
\]
In particular the independence concerns a tag and its own centered measurement. It does not assert independence between neighboring tags.

To pass to one cloud, use the local conditional expectation $J_A$ of Section 7 and truncate the kernel of $Z_i$ outside $B(q_i,A)$, for fixed $A\ge1$. The variance of the discarded part is at most
\[
 \frac C L\int_A^\infty r^{-4}r^2\,dr=\frac C{AL},
\]
by the decay of $\nabla\Gamma_l$. For any $\delta>0$ the chance that this changes $I_i$ is bounded by $C\delta+C/(AL\delta^2)$, by the normal density and Chebyshev's inequality. The localized products are independent at separations above $2A$, with variance of their weighted average bounded by $C(2A+h)^3/A_h$. First let $h$ tend to zero, then let $\delta$ decrease to zero and $A$ increase to infinity. The mean is given by the preceding factorization and the radial Riemann sum, since $u_i$ has limiting mass density $3u^2/(1-\beta^3)$ on $[\beta,1]$.
\end{proof}

This proves Theorem D. The joint limit also holds when we use $M_h^{\rm pair}$ in place of $M_h$. The absolute difference of the $2$ empirical fractions is bounded by the mass fraction where the $2$ threshold tests disagree, which tends to zero by Sections 7 and 10.

At $T$ the fraction moving inward tends to $1/2$, since $Q_\beta(0)=1/2$. For a tagged bulk particle the normalized advance
\[
 \frac{|a''(T)|L^{3/2}}{\varepsilon b'(T)\kappa}(T-\tau_i^r)
\]
has limiting law $Z/U$, where $Z$ is standard normal and $U$ is independent with the radial density just computed.

\section{What can be seen in projection?}

We started with photographs, so let us ask what becomes of the mass law if we keep only $2$ components of each velocity. For this calculation we still know the original labels of the particles, including their depth. Thus one can make the measurement on a simulation viewed from a given direction. A single ordinary photograph contains less information.

Fix a unit line of sight $\nu$ and let $P=I_3-\nu\nu^t$ project onto the plane of the sky. Cut a test ball $B$ into discs $B_z=B\cap\{q:q\cdot\nu=z\}$. Follow the particles of each disc, project their positions and measure the resulting area. Form the sum over layers
\[
 \mathcal A_h(t,B)=\int_{\mathbb R}
             area\big(P X_h(t,B_z)\big)\,dz .
\]
Here $dz$ measures \emph{initial label depth}. Overlapping layers count separately. For a uniform dilation by $a$ this integral is $a^2|B|$, whereas the physical volume is $a^3|B|$. Define $M_h^\perp$ by the rule of Section 2 with $\partial_t\log\mathcal A_h\le0$ in place of the volume test.

\begin{thm}
For the ejecta of Section $10$ and any fixed direction of projection, the limiting mass fraction with $M_h^\perp(q_i,c)\ge m$ is
\[
 F_c^\perp(m)=2\overline\Phi\left(\sqrt{\frac56}\,c\sqrt m\right)
\]
for $c,m>0$, with convergence in probability.
\end{thm}
\begin{proof}
Use an orthonormal frame with last axis $\nu$. Within each disc the projected map is a small Lipschitz perturbation of multiplication by $a$. Hence it is injective with positive planar Jacobian. If $F_2$ is the upper left $2\times2$ block of $D_qX_h$ in this frame, change of variables and integration over $z$ give $\mathcal A_h=\int_B\det F_2$. The calculation of Section 5 with this block gives
\[
 \partial_t\log\mathcal A_h
 =2\frac{a'}a-\varepsilon\left(\frac ba\right)'
       Tr\big(P\langle D^2\psi_l\rangle_B\big)+o(\varepsilon)
\]
in the bulk. Indeed the quadratic errors are still $O(h^{1-o(1)})$ and the linear error is bounded on the boundary of the full ball after integrating in depth. This works also after one time derivative, so the sign change is a genuine reversal.

At $t_h(c)$ the limiting test in inverse mass is $Tr(P\mathcal T_s)\ge 2c/3$. By Section 6 this projected trace is Brownian with variance rate
\[
 \frac{(Tr P)^2+2Tr(P^2)}{15}
 =\frac8{15}.
\]
Thus the barrier in standard units is $(2c/3)/\sqrt{8/15}=\sqrt{5/6}\,c$. The maximum comparison, spatial averaging and reflection argument of Section 7 apply unchanged.
\end{proof}

For $c\sqrt m=1$ the projected fraction is about $36.1$ percent, compared with $31.7$ percent for the volume. There is also a simple way to quantify disagreement at one fixed radius. At $T$ the signs are determined in the limit by the $2$ centered Gaussian traces. Their covariance is $2s/3$, so their correlation is $\sqrt{5/6}$. The probability of opposite signs is
\[
 \frac1\pi\arccos\sqrt{\frac56}\simeq 0.134 .
\]
Indeed the $2$ normalized variables are projections of a planar standard normal onto axes making the indicated angle. The direction is uniform, and $2$ sectors give disagreement. This last calculation concerns a single ball, before scanning over radii.

With $3$ perpendicular lines of sight the $3$ projections sum to $2I_3$. Half the sum of the $3$ logarithmic area rates therefore recovers the logarithmic volume rate up to $o(\varepsilon)$. One must combine the rates before looking for the first crossing.

\subsection*{How small can the perturbation be?}

We chose $\varepsilon=h^{3/4}$ for simplicity. By comparing the errors of neighboring particles we can allow a perturbation much larger than the mesh. By exploiting the symmetry of the pair count we can also make it much smaller.

\begin{thm}\label{amp}
In the matched experiments of Sections $2$ and $10$ the volume, directional, radial (for the ejecta), projected and pair count laws hold with $\varepsilon=h^\gamma$ for every fixed
\[
 0<\gamma<2.
\]
For the pair count we may use any $r=h^\nu$, $0<\nu<1$. The $2$ snapshots may be taken at $t_h(c)$ and $t_h(c)+s_h$ with any $0<s_h=o(\varepsilon)$, for instance $s_h=h^2$.
\end{thm}
\begin{proof}
Put $E_i=x_i-X(t,q_i)$ and use both errors
\[
 e=\max_i|E_i|,\qquad
 b_h=\max_{i\ne j}\frac{|E_i-E_j|}{|q_i-q_j|}.
\]
Include the remnant when present with $q_*=0$. Stop when $b_h$ reaches half the lower Lipschitz constant of $X$. Until then the particles stay separated, even along the straight interpolation between the $2$ configurations. The bound $CL e$ for the force error in Section 4 still holds. We claim that the difference of these force errors at labels $i,j$ is at most $CL b_h d$ for $d=|q_i-q_j|$.

Indeed the mass within distance $s$ of a label, omitting that label, is $O(s^3)$, also for the remnant experiment since $M_*=O(R_*^3)$ and no ejecta label lies closer than $R_*$. Thus the sum of $m_k/|q_k-q_i|^2$ out to distance $Cd$ is $O(d)$, and the sum with exponent $3$ over all other labels is $O(L)$. For sources within $Cd$ of either label, the change in each kernel is bounded by $Cb_h$ times the inverse square of its label distance to the receiver. This gives $O(b_h d)$, counting the mutual forces separately.

For a farther source put $s=|q_k-q_i|$. The change in its kernel at $i$ is
\[
 \int_0^1 DK(X_k-X_i+v(E_k-E_i))(E_k-E_i)\,dv ,
 \qquad X_i=X(t,q_i).
\]
In passing from $i$ to $j$ the last factor changes by at most $b_h d$. The derivative changes by $O(d/s^4)$ since the arguments differ by $O(d)$ and stay at distance at least a constant times $s$ from zero for $C$ large. Thus the difference is $O(b_h d/s^3)$, proving the claim.

The continuum Taylor remainder in Section 3 has differences $O(\varepsilon^2 L^p d)$ by the same splitting. Indeed the kernel remainder uses $D^2K$ on the interpolated background with $2$ factors of displacement difference. Nearby it is $O(\varepsilon^2 L^p/s^2)$. Far away the factors are $O(\varepsilon L^p s)$ and change by $O(\varepsilon L^p d)$, while $D^2K$ changes by $O(d/s^5)$. The far integral costs at most one logarithm since $d\ge h$. The same estimates hold in the annulus, including the point contribution at the ejecta and the integral at the origin. The background position and displacement of the remnant are zero, and its self-interaction is omitted. For the quadrature error simply divide twice the bound of Section 4 by $d\ge h$.

Integrate each error twice with zero initial data. The comparison with the hyperbolic cosine in Section 4, with source terms $C(h^2+\varepsilon^2)L^p$ and $C(h+\varepsilon^2)L^p$, gives
\[
 e\le e_h=(h^2+\varepsilon^2)h^{-o(1)},\qquad
 b_h\le B_h=(h+\varepsilon^2)h^{-o(1)}
\]
with the same bounds for velocity and acceleration errors. In particular $b_h=o(1)$ closes the continuation argument. Interpolation gives the same bounds for the uniform and gradient errors respectively, including the smooth interpolation cost. Since
\[
 L^p(e_h+B_h^2)=o(\varepsilon)
\]
for each fixed $p$, both the boundary and quadratic errors of Section 5 are admissible, also for the projected test. The uniform error suffices for the radial estimates.

For the pairs take $r=h^\nu$, $0<\nu<1$. Then $r+h/r$ tends to zero faster than any inverse power of $L$, and the lower separation bound gives $|z|\le C$ for contributing pairs. The $C^2$ comparison of $y$ with $az$ in Section 7 now costs $O(\varepsilon L^p+B_h)$ since $|z|\le C$. In the window $|a'|\le\varepsilon L^k$ the expansion of $\nabla\varphi(y)\cdot y'$ must retain the term
\[
 \nabla\varphi(az)\cdot(E_i'-E_j')/r.
\]
The remaining error is $O(\varepsilon r L^p+(\varepsilon L^p+B_h)^2)=o(\varepsilon)$, using $|E_i^{\prime}-E_j^{\prime}|/r\le B_h|z|$. By oddness the normalized sum of the displayed terms equals twice the part with $E_i'$. For each label farther than $Cr$ from the boundary the sum of $\nabla\varphi(az)$ over its partners vanishes exactly by lattice symmetry. The remaining fraction of labels is $O(r/R)$, so the normalized contribution is $O(e_h/R)=o(\varepsilon)$. As in Section 7 we apply the resulting estimate at the volume maximum, which belongs to the window for large enough $k$. The positive second derivative of the logarithmic count gives the comparison of times. The gap $s_h=o(\varepsilon)$ then gives the same snapshot argument.
\end{proof}

We can even work at the mesh scale if we keep the lattice sum instead of replacing it by an integral. Take the weight $\varphi(z)$ proportional to $(1-|z|^2)_+^4$.

\begin{cor}
For $r=\lambda h$ with $2<\lambda<2\sqrt2$, the weighted count still has a unique minimum at distance $o(\varepsilon)$ in time from the volume maximum, uniformly over the tested balls with probability tending to $1$. The mass and snapshot conclusions are unchanged. Near $T$ each label in the interior contributes only its $6$ nearest lattice neighbors.
\end{cor}
\begin{proof}
The same estimates give $P_{B,h}(t)=f_\lambda(a(t))+o(1)$ in $C^2$, where
\[
 f_\lambda(v)=\lambda^{-3}\sum_{n\in\mathbb Z^3-\{0\}}\varphi(vn/\lambda).
\]
Indeed only boundedly many offsets occur, and the boundary fraction is $O(h/R)$. The $6$ unit vectors give $f_\lambda'<0$ on the range of $a$, and near $T$ all longer offsets are excluded since $\lambda<2\sqrt2$. Thus the derivative has the desired strict signs away from $T$, and the second derivative is strictly positive near $T$.

By reflections and permutations, for any matrix $A$ we have
\[
 \lambda^{-3}\sum_{n\ne0}\nabla\varphi(an/\lambda)\cdot A(n/\lambda)
       =\frac{f_\lambda'(a)}3 Tr(A).
\]
The term in $E_i'-E_j'$ still costs $O(e_h/R)$ by oddness. Applying the identity to $A_i$ in the same time window as before gives
\[
 P_{B,h}'=f_\lambda'(a)\left(a'-\frac{\varepsilon b'}3\langle\Delta\psi\rangle_B\right)
          +o(\varepsilon).
\]
At the volume maximum the parenthesis is $o(\varepsilon)$ by Section 5. The positive second derivative near $T$ proves the comparison of times, which suffices for both mass tests.
\end{proof}

In Cassiopeia A the boundary of a bright knot can change because different gas starts emitting. To compare the test with observations one would have to identify the same matter on successive images, recover the layer information and account for shock heating and radiative transfer. The motion of a knot, the contraction of the matter inside it and the fading of its image are separate questions. Our model addresses the first $2$. Following the returning ejecta all the way to accretion remains a separate problem.

\end{document}